\documentclass[11pt]{article}
\usepackage[a4paper,margin=25mm,top=26mm,bottom=26mm,headheight=15pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,array,microtype,xcolor,enumitem,fancyhdr,needspace,tikz,longtable}
\usepackage[unicode,hidelinks,bookmarksnumbered=true]{hyperref}
\definecolor{marine}{HTML}{12304B}\definecolor{teal}{HTML}{096359}\definecolor{rust}{HTML}{934526}
\hypersetup{colorlinks=true,linkcolor=teal,citecolor=teal,urlcolor=teal,
  pdftitle={Chiral obstructions on the half cube},pdfauthor={Aditya Bhattad},
  pdfsubject={Scaling the secant deformation to Weil tenfolds and to other fields, and what partial loci can reach}}
\makeatletter
\renewcommand\section{\@startsection{section}{1}{0pt}{-2.4ex plus -1ex minus -.2ex}{1.4ex plus .2ex}{\normalfont\Large\bfseries\color{marine}}}
\renewcommand\subsection{\@startsection{subsection}{2}{0pt}{-2ex plus -1ex minus -.2ex}{1ex plus .2ex}{\normalfont\large\bfseries\color{teal}}}
\renewcommand\paragraph{\@startsection{paragraph}{4}{0pt}{1.5ex plus .5ex minus .2ex}{-.8em}{\normalfont\bfseries\color{teal}}}
\makeatother
\newcommand{\parthead}[2]{\par\needspace{14\baselineskip}\bigskip\pdfbookmark[0]{Part #1. #2}{part#1}{\sffamily\bfseries\color{teal}PART #1\par}\vspace{2pt}{\LARGE\bfseries\color{marine}#2\par}\vspace{4pt}{\color{teal}\hrule height .7pt}\vspace{6pt}}
\setlist{itemsep=.25em,topsep=.2em,leftmargin=1.7em}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Z}{\mathbb Z}\newcommand{\Q}{\mathbb Q}\newcommand{\C}{\mathbb C}\newcommand{\R}{\mathbb R}
\newcommand{\F}{\mathbb F}
\newcommand{\cO}{\mathcal O}\newcommand{\cK}{\mathcal K}
\newcommand{\cS}{\mathcal S}\newcommand{\cB}{\mathcal B}\newcommand{\cV}{\mathcal V}
\newcommand{\ch}{\operatorname{ch}}\newcommand{\rk}{\operatorname{rk}}
\newcommand{\ev}{\operatorname{ev}}\newcommand{\Ext}{\operatorname{Ext}}
\newcommand{\Hom}{\operatorname{Hom}}\newcommand{\img}{\operatorname{im}}\newcommand{\ad}{\operatorname{ad}}
\newcommand{\vol}{\operatorname{vol}}\newcommand{\SU}{\operatorname{SU}}\newcommand{\SL}{\operatorname{SL}}\newcommand{\GL}{\operatorname{GL}}
\newcommand{\eps}{\varepsilon}\newcommand{\ii}{\mathrm i}
\newcommand{\gam}{\gamma}
\newcommand{\XG}{X_\Gamma}
\newcommand{\repourl}{https://github.com/pissedmf/chiral-obstructions-half-cube}

\newcommand{\repo}[1]{\href{\repourl/blob/main/#1}{\texttt{#1}}}
\newcommand{\src}[2]{\href{\repourl/blob/main/#1}{\texttt{#2}}}

\newcommand{\fl}[1]{\lfloor #1\rfloor}
\newcommand{\Zh}{\widehat Z}

\begin{document}
\thispagestyle{plain}
{\color{marine}\huge\bfseries Chiral obstructions on the half cube\par}
\medskip
{\color{teal}\large Scaling the secant deformation to Weil tenfolds and to other fields,\\ and what partial loci can reach\par}
\medskip
{\sffamily\bfseries Aditya Bhattad}\enspace {\small\sffamily \quad$\cdot$\quad 4 January 2027 \quad$\cdot$\quad \href{\repourl}{code and source notes}}\par
\smallskip
{\small\sffamily\color{teal}Research, exposition and Lean formalization by Grok 5 in Grok Build}

\begin{abstract}\noindent
A series of unpublished notes, distributed with this paper, deforms a sum of eight shifted line bundles on a product of four elliptic curves, arranged on a half cube, and transports the result to a fifteen-dimensional family of split Gaussian Weil eightfolds on which the Weil classes become algebraic. We ask how far this construction scales. For products of any number $n$ of curves we find that its obstructions are governed by a chiral calculus: the conserved trace identities obey a crossing rule for chords on a circle, the moduli and hidden obstructions are the cohomology of a cubical complex, and the phases of the leading solution on any cycle of length at least five are locked so that all quartic obstructions share one chirality. On five curves this closes an all-orders induction and yields, under the same transport as before, a locus of dimension at least fifteen of Hodge-generic split Weil tenfolds whose powers satisfy the Hodge conjecture. For longer cycles we identify, and certify in two cases, a transfer-matrix law for higher obstructions. For other imaginary quadratic fields, including $\Q(\sqrt{-3})$, the leading equation and the transport extend but no higher lift was found. We then determine exactly what loci of positive codimension imply for smaller Weil varieties, which gives a precise budget under which one imperfect construction in all dimensions would settle every rank for a fixed field. An accompanying Lean development checks the combinatorial and algebraic core of these results and of the notes on which they build.
\end{abstract}

\section{Introduction}\label{sec:intro}

\subsection{Background}
Markman proved the algebraicity of Weil classes on abelian sixfolds of split Weil type by deforming secant sheaves on threefolds \cite{M1,M2}; see also \cite{Perry,W}. The unpublished notes \cite{D,Q}, distributed with this paper, attempt the next case by hand. On $X=E_1\times\dots\times E_4$ they take the eight line bundles $\boxtimes L_i^{\pm1}$ with an even number of signs $+$, shifted so that the total Chern character is $4\cos\theta$, and solve the Maurer--Cartan equation in a curved, partly noncommutative deformation. When the first-order term is supported on a four-cycle of axes, a quadratic trace identity lets two parameters absorb four obstructions at every order. An Orlov-type transform carries the solution and its dual to $X\times X$, and one obtains Weil classes on a locus of dimension at least $15$ in the $16$-dimensional moduli space of split Weil eightfolds for $\Q(\ii)$. Later notes argue that this locus is a divisor \cite{S16}, find further families of the same kind \cite{T12}, and draw consequences for varieties of abelian type \cite{AT}.

Two questions motivate the present paper. Does the method extend to other dimensions, in particular to $n=5$, where the Euler-characteristic obstruction that hampers semiregularity on fourfolds is absent \cite{r131}? And does it extend to other fields such as $\Q(\sqrt{-3})$? Outside these two fields, constructions of nonsplit Weil sixfolds through covers of curves appear to stall \cite{r75}. Behind both lies the hope that an imperfect but uniform construction might accomplish what a perfect one in a single dimension has not.

\subsection{Results}
\paragraph{Structure in every dimension.} Write period deformations as a complex matrix $Z=K+\ii D$. In the basis $\gam_{ab}(c)=\ii^{c_b-c_a}$ of functions on the half cube, the conserved traces $\tau(\ev(\eta)R^j)$ of \cite{Q,lift} become combinatorial. On a cycle of axes a product of $j$ chord terms survives only if orientations alternate around the circle; all odd powers vanish and all terms of one orientation span a subspace $I_n$ with $I_n^\perp=I_n$ (Theorem~\ref{thm:chords}). For an arbitrary graph $\Gamma$ of active axes, the moduli of leading solutions form $H^1$ of a cubical complex $\XG$, and the obstruction space is $H^2(\XG)$ plus an explicit diagonal part (Theorem~\ref{thm:decomp}). The leading equations couple neighbouring length-two paths, and around any cycle of length at least five this coupling forces every quartic obstruction into $I_n$ or into its mirror image (Theorem~\ref{thm:lock}).

\paragraph{The tenfold.} For $n=5$ the complex $X_{C_5}$ is a closed nonorientable surface, the five moduli map isomorphically onto $I_5$, and the ten available quadratic traces are monomials. The induction closes (Theorem~\ref{thm:pentagon}), with explicit leading equations $\Zh_{v-1,v+1}^2=\frac{F_v}8S_{v-1,v}S_{v,v+1}$. Transport and detection work in odd dimension, and granting them one obtains a subvariety of dimension at least $15$ of the $25$-dimensional moduli space of split Gaussian Weil tenfolds, at whose very general points the Hodge conjecture holds on all powers (Theorem~\ref{thm:tenfold}).

\paragraph{Longer cycles.} From $n=6$ on, obstructions appear on longer chords and in $H^2(X_{C_n})$. The lowest-order term on a chord of any length appears to obey a local transfer law built from the quartic data alone (Conjecture~\ref{conj:law}), which we certify exactly for lengths three and four. It predicts that the obstructions coming from such terms vanish when $Z$ is supported in one direction around the cycle, and at order six computation shows that all obstructions then vanish.

\paragraph{Other fields.} Weighted half cubes solve the leading equation for every $\Q(\sqrt{-q})$ in dimension up to four, and on trees in all dimensions; the transport generalizes completely (\S\ref{sec:fields}). Scalar seeds in dimension four or more exist only for $\Q(\ii)$ and $\Q(\sqrt{-3})$. Attempts at higher orders fail through matrix-valued or off-diagonal obstructions.

\paragraph{Reach.} A supplied locus of codimension $c$ transfers to every smaller target exactly when its conormal restricts injectively to some placement of the completing blocks (Theorem~\ref{thm:crit}). A completing $2k$-fold absorbs codimension $k$ unconditionally and $k^2$ generically. Our fifteen-dimensional tenfold locus is too small for any global consequence. If instead some construction had codimension $c(n)$ with $n-c(n)\to\infty$, all ranks for that field would follow (Theorem~\ref{thm:budget}). Section~\ref{sec:limits} records limits on escaping within the half cube and on assembling large cycles from small seeds.

\subsection{Status and sources}
No case of the Hodge conjecture on a full moduli space is proved here. The results of \S\S\ref{sec:chiral}--\ref{sec:pentagon} concern the deformation model of \cite[\S3]{Q}. Theorem~\ref{thm:tenfold} inherits the standing of the transport in \cite[\S11]{Q}, for which \cite{transport} supplies an independent check. Section~\ref{sec:ladder} separates what is certified from what is conjectural or numerical. Parts~II and~III summarize four supplementary notes \cite{Nfields,Ntransfer,Nescape,Nmoon} written for this paper.

We also build on four earlier unpublished notes, likewise distributed with this paper: the power-trace criterion \cite{lift}, its study on actual objects \cite{abobj}, the audit of the transport \cite{transport}, and the analysis of the $15/16$ barrier \cite{barrier}. Among external preprints, the theorems of \cite{CM,W,G} are used as inputs in \S\ref{sec:transfer} and for the remark on CM factors after Theorem~\ref{thm:tenfold}; nothing in Part~I otherwise depends on them. Unrefereed preprints from rStation and Hexagon serve as context, except where a consequence is explicitly marked as conditional on \cite{r67}. This paper is unrefereed and we make no claim of priority. Section~\ref{sec:formal} describes which steps have been checked in Lean and records how this paper was produced.

\parthead{I}{The half cube in every dimension}
\section{The half cube and its chiral calculus}\label{sec:chiral}

\subsection{The seed in dimension \texorpdfstring{$n$}{n}}\label{ssec:seed}
Let $X=E_0\times\dots\times E_{n-1}$ be a product of elliptic curves, $L_i=\cO_{E_i}(0)$ and $\theta_i=c_1(L_i)=p_iu_i$, with $p_i$ of type $(1,0)$ and $u_i$ of type $(0,1)$. Let $\cV\subset\{0,1\}^n$ be the set of vectors of even weight. For $c\in\cV$ put $\eps_i(c)=2c_i-1$, $t_c=-|c|/2$ and
\[
M_c=\boxtimes_iL_i^{\eps_i(c)},\qquad F=\bigoplus_{c\in\cV}M_c[t_c].
\]
Since $(-1)^{t_c}=\ii^{|c|}$ on $\cV$ and $(1-\theta_i)+\ii(1+\theta_i)=(1+\ii)(1+\ii\theta_i)$,
\begin{equation}\label{eq:char}
\ch F=\alpha\,e^{\ii\theta}+\bar\alpha\,e^{-\ii\theta},\qquad \alpha=\tfrac12(1+\ii)^n,\quad\theta=\textstyle\sum_i\theta_i .
\end{equation}
For $n=4$ this is the seed of \cite{D,Q} up to an odd shift. For $n=5$, $\alpha=-2-2\ii$.

We work throughout in the curved Moyal--Dolbeault model of \cite[\S3]{Q}, whose formulas do not depend on $n$. A deformation is given by a symmetric matrix $K$ and a skew matrix $D$ with entries in $s^2\C[[s]]$; we write $k_{ij}=K_{ij}$, $d_{ij}=D_{ij}$ and $Z=K+\ii D$. On $M_c[t_c]$ the coefficient of $u_iu_j$ in the curvature is
\[
\mu_{ij}(c)=d_{ij}(1+\eps_i\eps_j)+k_{ij}(\eps_j-\eps_i).
\]
Both sides change sign when $i$ and $j$ are exchanged, so the formula may be read for ordered pairs.

An \emph{arrow} along an edge $e=\{i,j\}$ goes from $c$ to $c^e$ and uses a section $x\in H^0(L_i^2)$ if $c_i=0$ and a Serre-dual form $y\in H^1(L_i^{-2})$ if $c_i=1$, likewise at $j$. Its shifted degree is one. Write $p_e(c)=c_i+c_j\bmod2$. The composite of the arrow and its reverse is $\ell_{ij}(c)\,u_iu_j$ with $\ell_{ij}(c)=(-1)^{(1-c_j)c_i}$ for $i<j$, and $\ell_{ij}\mu_{ij}$ equals $2d_{ij}$ if $p_e=0$ and $2k_{ij}$ if $p_e=1$. As in \cite[\S10]{Q} we give both arrows of such a loop the weight $w_{e,0}$ or $w_{e,1}$, where $w_{e,0}^2=-2d_e$ and $w_{e,1}^2=-2k_e$, times mutually inverse phases $\zeta_e(c)$, $\zeta_e(c^e)=\zeta_e(c)^{-1}$. Then the diagonal part of the \emph{primary equation} $\delta^2=-\mu$ holds.

For a graph $\Gamma$ on the axes, $\delta$ is the sum of the arrows along its edges. Distinct edges at one axis use distinct eigenlines of a fixed translation of order two, so their composites vanish. For disjoint edges $e,f$ the two orders of composition differ by the Koszul sign $(-1)^{p_ep_f}$. Hence $\delta$ solves the primary equation if and only if, around every square,
\begin{equation}\label{eq:square}
\frac{\zeta_e(c)\,\zeta_f(c^e)}{\zeta_f(c)\,\zeta_e(c^f)}=(-1)^{1+p_ep_f}.
\end{equation}

\subsection{Chiral coordinates}
For an axis $a$ put $\alpha_a(c)=\ii^{-c_a}$, $\beta_a(c)=\ii^{c_a}$, and for $a\ne b$
\[
\gam_{ab}=\alpha_a\beta_b=P_{ab}+\ii Q_{ab},\qquad P_{ab}=\tfrac12(1+\eps_a\eps_b),\quad Q_{ab}=\tfrac12(\eps_b-\eps_a).
\]
For a set $S$ of axes write $\eps_S=\prod_{i\in S}\eps_i$. A direct expansion gives
\begin{equation}\label{eq:muchiral}
\mu_{ab}=-\ii\bigl(Z_{ab}\gam_{ab}-Z_{ba}\gam_{ba}\bigr).
\end{equation}
Thus a diagonal coefficient $\xi\gam_{ab}+\eta\gam_{ba}$ of $u_au_b$ is cancelled by the period correction $\Delta Z_{ab}=-\ii\xi$, $\Delta Z_{ba}=\ii\eta$. We call $\gam_{ab}$ and $\gam_{ba}$ the two \emph{chiralities} of the pair.

Let $v_i$ and $w_i$ be the generators of $HT^1(E_i)$ acting on cohomology by contraction with $\partial_i$ and by $u_i\wedge$, so that $\ev(v_i)=\eps_iu_i$ and $\ev(w_i)=u_i$ on $M_c$. Then $(v_i-\ii w_i)e^{\ii\theta}=0$, $(v_i+\ii w_i)e^{-\ii\theta}=0$, and
\[
\ev\bigl((v_a+\ii w_a)(v_b-\ii w_b)\bigr)=2\gam_{ab}\,u_au_b .
\]
The annihilator of $\ch F$ in $HT^2$ is spanned by these mixed products, and $Z_{ab}$ is the coordinate along $(v_a+\ii w_a)(v_b-\ii w_b)$.

The functions on $\cV$ satisfying the linear trace relation $f(c^e)=(-1)^{p_e}f(c)$ for $e=\{a,b\}$ (Lemma~\ref{lem:trace}) are exactly the combinations $\sum_S f_S\,\eps_S\gam_{ab}$, $S$ running over subsets of the other axes. Because $\eps_a\eps_b\gam_{ba}=\gam_{ab}$ and $\eps_{\{0,\dots,n-1\}}=(-1)^n$ on $\cV$,
\begin{equation}\label{eq:compl}
\eps_{S'}\gam_{ba}=(-1)^n\eps_S\gam_{ab},\qquad S'=\{0,\dots,n-1\}\setminus(S\cup\{a,b\}).
\end{equation}

\subsection{Conserved traces}
Keep the notation of \cite[\S10.1]{Q}: $Q$ is the shifted differential, $\Omega$ the curvature, $X_i(c)=(-1)^{t_c}u_i$, $E_i=\eps_iX_i$, so that $[Q,\partial_i]=-\ad E_i$, and $\tau$ is the integrated supertrace. For a cochain $U=O(s)$ of degree one put $R=\Omega+QU+U\star U$ and $Y_i=E_i+\partial_iU$.

\begin{lemma}\label{lem:trace}
Let $R=s^NR_N+O(s^{N+1})$ with $K,D$ as above. For every $j\ge1$ and every $\eta\in HT^{n-2j}$,
\[
\tau\bigl(\ev(\eta)\,R_N^{\,j}\bigr)=0 .
\]
For $j=1$ this says that the diagonal coefficient $f$ of $u_iu_j$ in $R_N$ satisfies $f(c^e)=(-1)^{p_e}f(c)$.
\end{lemma}
\begin{proof}
Adjoin exterior variables $\pi_i$ and a scalar $\lambda$. The derivation $\mathbb D_\lambda=Q+\ad U+\lambda^{-1}\sum\pi_i\partial_i$ has curvature $R+\lambda^{-1}\sum\pi_iY_i$. Replacing $U$ by $zU$, the $z$-derivative of this curvature is $\mathbb D_\lambda U$, so by cyclicity of $\tau$ and the Bianchi identity the quantity
\[
\Psi(\lambda)=\tau\Bigl(X_S\exp\bigl(\lambda R+\textstyle\sum_i\pi_iY_i\bigr)\Bigr)
\]
does not depend on $z$. This is the argument of \cite[\S10.1]{Q} with the powers of $R$ separated by $\lambda$. The coefficient of $\lambda^j\pi_T$ is, up to a constant, the symmetrized trace of $j$ factors $R$ and the $Y_i$, $i\in T$. At $z=0$ it equals $\langle\text{top},\,\eta\,\xi^j\lrcorner\ch F\rangle=0$ for $\eta=w_Sv_T$ and $\xi$ the class of $(K,D)$ \cite[Prop.~1.2]{lift}. At $z=1$ its coefficient of $s^{jN}$ involves only $R_N$ and $E_i$. For $j=1$ the characters $\eps_T$, $T$ disjoint from $e$, separate all pairs $\{c,c^e\}$.
\end{proof}

As in \cite{Q}, if the transferred curvature vanishes below order $N$ then so does $R$, and $R_N$ is the harmonic representative of the transferred curvature.

\subsection{Power traces of chiral monomials}
A \emph{chiral monomial} is a term $\eps_S\gam_{ab}u_au_b$ with $a,b\notin S$. Given monomials $m_r=\eps_{S_r}\gam_{a_rb_r}$, $r=1,\dots,j$, where $j\ge1$, with pairwise disjoint endpoint sets, let $I$ be the set of the $2j$ endpoints. The traces of Lemma~\ref{lem:trace}, for all insertions on the complement of $I$, amount to the sums
\[
\langle m_1\cdots m_j\rangle_{c'}=\sum_{c\in\cV,\ c|_{I^c}=c'}\ii^{|c|}\prod_r\eps_{S_r}(c)\gam_{a_rb_r}(c)
\]
for fixed bits $c'$ outside $I$. Define the \emph{branch} $\sigma(k)=\pm1$ of an endpoint $k\in I$ to be $+1$ if $k$ is some $a_r$ and $-1$ if it is some $b_r$, multiplied by $-1$ for each $S_{r'}$ containing $k$.

\begin{proposition}[branch rule]\label{prop:branch}
$\langle m_1\cdots m_j\rangle_{c'}\ne0$ if and only if all $2j$ branches agree.
\end{proposition}
\begin{proof}
On the full cube the summand is a product over $k\in I$ of $\ii^{c_k}\ii^{-\sigma(k)c_k}$. Summing over both values of $c_k$ gives $2$ if $\sigma(k)=1$ and $0$ otherwise. The restriction to $\cV$ inserts $\frac12(1\pm\prod_k(-1)^{c_k})$, and the second term exchanges the roles of the two signs. The sum is therefore nonzero exactly when all $\sigma(k)$ equal $+1$ or all equal $-1$.
\end{proof}

In particular a single monomial has vanishing trace, and for $j=2$ a monomial with $S=\varnothing$ pairs to zero with every monomial: its endpoints have opposite branches unless exactly one of them lies in $S_2$, in which case the endpoints of $m_2$ have opposite branches. So the ambient curvatures lie in the radical of all quadratic traces on diagonal cochains. For $j\ge3$ this can fail, and higher traces must be read on actual representatives.

\subsection{Chords of a cycle}
Now arrange the axes on a circle in the order $0,1,\dots,n-1$. For a chord $\{a,b\}$ and one of the two arcs joining $a$ to $b$, with interior $S$, consider the two monomials $\eps_S\gam_{ab}$ and $\eps_S\gam_{ba}$. Call the monomial \emph{positive} if travelling from its first index to its second in increasing order traverses $S$, and \emph{negative} otherwise. By \eqref{eq:compl} the orientation does not depend on which arc is used.

\begin{theorem}\label{thm:chords}
Let $j\ge1$, let $m_1,\dots,m_j$ be chord monomials with distinct endpoints, and list the $2j$ endpoints in cyclic order.
\begin{enumerate}[label=(\alph*)]
\item The trace is nonzero if and only if consecutive endpoints belong to monomials of opposite orientation.
\item Consequently each chord must cross an odd number of the others. In particular all traces of odd degree vanish, and for $j=2$ the two chords must cross and have opposite orientation.
\item The span of all positive monomials is isotropic for the traces of every degree.
\end{enumerate}
\end{theorem}
\begin{proof}
Let $N(g)$ be the number of chosen arcs covering a gap $g$ between consecutive endpoints, and let $o_r=\pm1$ be the orientation of $m_r$. At the left end of a positive arc the branch is $(-1)^{N(\text{left})}$; at its right end it is $-(-1)^{N(\text{right})}=(-1)^{N(\text{left})}$. For negative arcs both signs are reversed. Hence $\sigma(k)=o(k)(-1)^{N(\text{gap before }k)}$. Passing an endpoint changes $N$ by one, so consecutive branches agree if and only if consecutive orientations differ. This proves (a) and (c). For (b), the two endpoints of one chord have the same orientation, so an odd number of endpoints lies between them, and this number is congruent modulo two to the number of crossings. A graph in which every vertex has odd degree has an even number of vertices.
\end{proof}

For the cycle $C_n$, $n\ge5$, let $O_n$ be spanned by one positive and one negative monomial for each chord of length at least two; we shall see in \S\ref{sec:cube} that this is the diagonal obstruction space. Let $I_n\subset O_n$ be the span of the positive monomials.

\begin{corollary}\label{cor:max}
$\dim O_n=n(n-3)$, $\dim I_n=n(n-3)/2$, and $\{h\in O_n: \langle I_n,h\rangle=0\}=I_n$ for the quadratic traces. The same holds with the orientations exchanged.
\end{corollary}
\begin{proof}
Four points on a circle admit only one crossing pair of chords, so each set $I$ sees a single pair of chords and the conditions decouple. For a negative monomial on the chord from $a$ to $b=a+L$, $2\le L\le n-2$, the positive monomial on the chord from $a-1$ to $a+1$ crosses it.
\end{proof}

\section{The cubical complex of a graph}\label{sec:cube}

\subsection{Definition and cohomology}
Let $\Gamma$ be a connected graph on the set of axes. The \emph{cubical complex} $\XG$ has vertex set $\cV$ and one $k$-dimensional cube for each matching $M$ of $k$ edges of $\Gamma$ and each orbit in $\cV$ of the flips along $M$. Write $\cK_\Gamma$ for the matching complex of $\Gamma$. Then $\XG$ is the quotient, by the cycle space of $\Gamma$, of the real moment-angle complex of $\cK_\Gamma$ sitting in the cube $[0,1]^{E(\Gamma)}$.

We use cellular cochains in the following model. For a function $z$ on $\cV$ put $(\sigma_ez)(c)=z(c^e)$. Let $C^k(\XG)$ consist of families $(z_M)$ indexed by matchings of size $k$, with $\sigma_ez_M=-z_M$ for $e\in M$, and
\[
(dz)_M=\sum_{e\in M}\pm(1-\sigma_e)\,z_{M\setminus\{e\}},
\]
with the sign of the position of $e$ in a fixed ordering. Evaluation at one corner of each cube identifies this with the cellular cochains.

For a set $A$ of axes let $J_A$ be the cut consisting of the edges with one end in $A$, and $\cK_J$ the subcomplex of $\cK_\Gamma$ induced on $J$.

\begin{proposition}\label{prop:hochster}
$H^i(\XG,\C)\cong\bigoplus_J\widetilde H^{i-1}(\cK_J,\C)$, the sum running over all cuts $J$ of $\Gamma$.
\end{proposition}
\begin{proof}
Decompose functions on $\cV$ into the characters $\chi_A(c)=(-1)^{|A\cap c|}$; since $\Gamma$ is connected these correspond bijectively to cuts. The line $\C\chi_A$ occurs in position $M$ exactly when $M\subset J_A$, and $1-\sigma_e$ acts on it by $2$ for $e\in J_A$. The corresponding summand of $C^\bullet(\XG)$ is the augmented simplicial cochain complex of $\cK_{J_A}$ shifted by one degree.
\end{proof}

\begin{corollary}\label{cor:b1}
For the cycle $C_n$, $n\ge5$, one has $b_1(X_{C_n})=n$, one class for each pair of adjacent edges. For the path $P_n$ on $n\ge4$ vertices, $b_1(X_{P_n})=2n-5$.
\end{corollary}
\begin{proof}
$b_1$ counts, over all nonempty cuts, the number of components of the $1$-skeleton of $\cK_J$ less one. In $C_n$ or $P_n$ an edge meets at most two others. If $\cK_J$ is disconnected and some component has two elements $e,e'$, every element of another component meets both, which forces that component to be a single edge between $e$ and $e'$. So the disconnected cases are two adjacent edges and three consecutive edges. Cuts of $C_n$ are the edge sets of even size, which excludes triples; every edge set of $P_n$ is a cut, giving $(n-2)+(n-3)$.
\end{proof}

\begin{proposition}\label{prop:surface}
$X_{C_5}$ has $16$ vertices, $40$ edges and $20$ squares. It is a closed nonorientable surface of Euler characteristic $-4$, with $H_1(X_{C_5},\Z)\cong\Z^5\oplus\Z/2$.
\end{proposition}
\begin{proof}
The disjointness graph on the edges of $C_5$ is again a pentagon, so every vertex link is a circle and every edge lies in two squares. By Proposition~\ref{prop:hochster}, $b_2=0$ because no $\cK_J$ contains a cycle. The torsion is computed from the Smith form of the boundary matrix.
\end{proof}

\subsection{Existence of phases}
Condition \eqref{eq:square} asks for a $1$-cochain on $\XG$ with values in $\C^\times$ whose coboundary is the given $\{\pm1\}$-valued $2$-cochain $\omega$. Such phases exist if and only if $\omega$ evaluates to $+1$ on every integral $2$-cycle, and phases in $\{\pm1\}$ exist if and only if this holds on every $2$-cycle modulo two. When they exist, solutions modulo rescaling of vertices form a torsor under $H^1(\XG,\C^\times)$.

\begin{proposition}\label{prop:feas}
\begin{enumerate}[label=(\alph*)]
\item Every cycle $C_n$, $n\ge4$, admits phases in the eighth roots of unity (\S\ref{sec:phases}).
\item Every connected graph on five vertices admits phases except $K_5$ and $K_5$ minus an edge. Among graphs on at most six vertices the minimal ones without phases are $K_5-e$, $K_{3,3}-e$ and the triangular prism.
\item If $\Gamma$ contains a cycle of length at least five, no phases with values $\pm1$ exist (Corollary~\ref{cor:lock}).
\end{enumerate}
\end{proposition}
Part (b) was obtained by enumerating all connected graphs on at most six vertices and solving the system \eqref{eq:square} in logarithms by Hermite normal form.

\begin{remark}\label{rem:clifford}
Matrix-valued phases remove every such obstruction. Multiply each arrow of raw degree $r$ out of $c$ by $(-1)^{rt_c}$. In this gauge the right side of \eqref{eq:square} becomes $-1$ when $p_e=p_f=0$ and $+1$ otherwise. Attaching to the arrows of type $p_e=0$ invertible matrices $A_e$ with scalar square, anticommuting for disjoint edges and commuting otherwise, solves the primary equation on any graph, provided enough channels are available. For $K_5$ the disjointness form has rank six over $\F_2$, so matrices of size eight suffice. We do not pursue higher orders in this setting.
\end{remark}

\subsection{The linearized obstruction space}
Let $\delta$ be a solution of the primary equation on $\Gamma$ with all weights nonzero. Consider the following \emph{sector} of $\Ext^\bullet(F,F)$: in degree one the arrows of $\Gamma$ in their channels; in degree two all diagonal classes $u_iu_j$ and the classes of minimal degree along matchings of two edges; in degree three the products of these with arrows. Assume that distinct matchings carry distinct channel vectors. This holds for cycles and paths with the two channels of $L_i=\cO(0)$.

Let $O_\Gamma$ be the space of closed degree-two cochains in the sector that satisfy the linear trace relation, modulo the image of $[\delta,-]$ and the ambient curvatures $\mu$.

\begin{theorem}\label{thm:decomp}
The kernel of $[\delta,-]$ on degree one, modulo infinitesimal rescalings of vertices, is isomorphic to $H^1(\XG)$. Moreover
\[
O_\Gamma\cong\bigoplus_{h\notin E(\Gamma)}O_h\ \oplus\ H^2(\XG),
\]
where $h$ runs over pairs of axes and $\dim O_h=2^{k(h)}-2$, $k(h)$ being the number of connected components of $\Gamma$ minus the two ends of $h$.
\end{theorem}
\begin{proof}
Let $U_e$ be the sum of the weighted arrows along $e$ and $R_e=U_e^2$, an invertible function times $u_e$. Then $U_ef=(\sigma_ef)U_e$, $U_eU_f=-U_fU_e$ for disjoint edges, and all other products of distinct $U_e$ vanish. For $x=\sum_eU_ex_e$,
\[
[\delta,x]=\sum_eR_e(1+\sigma_e)x_e+\sum_{e<f}U_eU_f\bigl((1-\sigma_e)x_f-(1-\sigma_f)x_e\bigr).
\]
The kernel consists of anti-invariant families with vanishing coboundary, and rescalings give the coboundaries $(1-\sigma_e)g$. This proves the first claim.

Write a degree-two cochain as $\sum_eR_eP_e+\sum_{e<f}U_eU_fz_{ef}+\sum_hD_hu_h$. The linear trace relation says $\sigma_eP_e=P_e$ and the analogous condition on $D_h$. The relevant commutators are
\[
[U_f,R_eP_e]=R_eU_f(1-\sigma_f)P_e,\qquad [U_e,U_eU_fz]=R_eU_f(1+\sigma_e)z,
\]
for $e<f$, together with $[U_g,U_eU_fz]=U_gU_eU_f(1-\sigma_g)z$ for a third disjoint edge. An edge meeting $h$ or $\{e,f\}$ in one axis kills the corresponding term. Hence closedness requires exactly that each $D_h$ be invariant under the edges of $\Gamma$ disjoint from $h$, and imposes separate conditions on $(P,z)$.

Subtracting $[\delta,\sum_eU_eP_e/2]$ clears all $P_e$. The remaining $z$ is anti-invariant and closed, that is a $2$-cocycle of $C^\bullet(\XG)$, and the corrections preserving $P=0$ change it by coboundaries. Finally the functions $D_h$ allowed form a space whose dimension is the index of the group generated by the flip along $h$ and the flips along edges disjoint from $h$. That group has rank $n-1-k(h)$, so the index is $2^{k(h)}$. The ambient curvatures on $h$ span two dimensions.
\end{proof}

The proof is constructive: at any order $N$, active diagonal terms are removed by the correction $-\frac12\sum_eU_eP_e$ at order $N-1$, and matching terms with vanishing class in $H^2$ by a further correction at the same order. Neither touches the $D_h$.

\begin{center}\small
\begin{tabular}{lcccccccccc}\toprule
$\Gamma$&$C_4$&$P_4$&$C_5$&$P_5$&$C_6$&$P_6$&$C_7$&$P_7$&$C_8$&$P_8$\\\midrule
$b_1$ (moduli)&5&3&5&5&6&7&7&9&8&11\\
$b_2$&0&0&0&0&5&2&14&8&24&18\\
$\sum_h\dim O_h$&4&4&10&14&18&30&28&52&40&80\\\bottomrule
\end{tabular}
\end{center}

On $C_n$, $n\ge5$, removing the ends of a chord leaves two arcs, so each $O_h$ is a plane and $\bigoplus_hO_h=O_n$. The classes in $H^2(X_{C_6})$ come from the three cuts formed by two opposite pairs of adjacent edges and from the full edge set.

\subsection{Which outputs occur}
For cycles and paths, give the edge $\{k,k+1\}$ the channel of character $1$ at axis $k$ and of character $0$ at axis $k+1$.

\begin{lemma}\label{lem:select}
Let $\Gamma=C_n$ or $P_n$ with these channels. Suppose the harmonic input is supported on the arrows of $\Gamma$ in odd powers of $s$ and $(K,D)$ in even powers. Then the transferred curvature vanishes at odd orders in $s$, and at even orders it is supported on diagonal classes and on minimal classes along matchings of two edges of $\Gamma$, in their own channels.
\end{lemma}
\begin{proof}
Expand the transferred curvature into trees. Take a tree with $j$ arrows in which edge $e$ occurs $m_e$ times, and let $J=\{e:m_e\text{ odd}\}$. Each operation in the tree commutes with the translations and with simultaneous inversion, and each insertion of $(K,D)$ is invariant under both.

The character of the output at axis $i$ is the number modulo two of edges of $J$ at $i$. It must vanish at every axis whose bit is unchanged, so $J$ has no vertex of degree two: $J$ is a matching, and the output uses its channels.

Let $o=2|J|$ and let $q$ be the output degree. Under inversion, inputs $x$ are even and $y,u_i$ odd. Comparing input and output along the same path as in \cite[\S3.4]{Q}, the parities are $j-o/2+\sum c_i$ and $q-o/2+\sum c_i$, summed over the changed axes. Hence $q\equiv j\pmod2$. For $q=2$ this forces $j$ even, and $o\le4$.
\end{proof}

On $C_4$, \cite{Q} upgrades both rules to global symmetries of $\delta$. For the translations this works on every $C_n$, using products of evenly many translations, because the characters of all edges add up to the all-one vector. For inversion it fails when $n$ is odd: a compensating vertex sign would have to change along every arrow, and going once around an odd cycle is a closed walk of odd length in $\XG$. Lemma~\ref{lem:select} is all that existence requires.

\section{Cherries and phase locking}\label{sec:cherry}

\subsection{The quartic term in chiral form}
A \emph{cherry} $(a,v,b)$ is a path of two edges $e=\{a,v\}$, $f=\{v,b\}$. The only contribution of the pure fourth-order operation to the diagonal is a sum over cherries of terms $D(c)\,u_au_b$, computed from the six words with two letters $e$ and two letters $f$ \cite[\S4]{Q}. That computation involves only the three axes and applies in any dimension. Write $K_v(w)$ for the elliptic constant attached to the cyclic order $w$ of channels at $v$, and abbreviate $K=K_v(efef)$, $K'=K_v(fefe)$, $K''=K_v(effe)$.

The four vertices reachable from $c$ along $e,f$ form a \emph{slice}, labelled $\varsigma(c)=c_a+c_v+c_b\bmod2$. The \emph{forward loop} runs around the slice raising $c_v$ along $f$ and lowering it along $e$. Put
\[
x=-(-1)^{[v<a]}K'\!\!\prod_{\text{forward loop}}\!\!W,\qquad
y=-(-1)^{[b<v]}K\!\!\prod_{\text{backward loop}}\!\!W,
\]
where $W$ denotes the full coefficient of an arrow and $[\,\cdot\,]$ is $1$ or $0$ according to the order of the tensor factors. Write $S_{ij}=Z_{ij}^2-Z_{ji}^2$.

\begin{lemma}\label{lem:cherry}
The contribution of the cherry $(a,v,b)$ to the coefficient of $u_au_b$ is
\[
D(c)=(x+y)P_{ab}+\eps_v(x-y)Q_{ab}\ +\ 2\ii K''\bigl(Z_{av}Z_{vb}\gam_{ab}-Z_{bv}Z_{va}\gam_{ba}\bigr).
\]
Moreover $\kappa:=xy=-KK'S_{av}S_{vb}$.
\end{lemma}
\begin{proof}
Substitute the sign table of \cite[\S4.4]{Q} for each of the six orderings of $a,v,b$. The alternating words contribute $x(-1)^{p_{ab}p_f}+y(-1)^{p_{ab}p_e}$, which is the first part. The words $eeff$, $ffee$ cancel and $effe$, $feef$ give the second part. For $\kappa$, the product of the weights around the loop is $16\,k_ed_ek_fd_f$ and $S_{ij}=4\ii k_{ij}d_{ij}$ for $i<j$; the two prefactors supply the remaining sign in every ordering.
\end{proof}

By \cite{hecke}, $KK'=F_v/16$ where $F_v=(e'-e'')^2$ is the squared difference of the two Weierstrass roots not belonging to the chosen point of order two, and $2K''=G^*-e_0/2$, with $e_0$ the root at that point and $G^*$ the regularized quasi-period of the Weierstrass zeta function. In particular $\kappa\ne0$ whenever $S_{av}S_{vb}\ne0$. The second part of $D$ is the correction $\Delta Z_{ab}=2K''Z_{av}Z_{vb}$, which \cite{hecke} identifies with a change of de Rham complement on $E_v$. Following that note we write $\Zh_{ab}=\Delta Z_{ab}-2K''Z_{av}Z_{vb}$ for the centred correction. From now on $D$ denotes the alternating part only.

On slice $\varsigma$ we have $\eps_vQ_{ab}=(-1)^\varsigma Q_{ab}$, so $D=\xi_\varsigma\gam_{ab}+\eta_\varsigma\gam_{ba}$ with
\[
\xi_\varsigma=\tfrac12\bigl((x+y)-\ii(-1)^\varsigma(x-y)\bigr),\qquad
\eta_\varsigma=\tfrac12\bigl((x+y)+\ii(-1)^\varsigma(x-y)\bigr).
\]
Thus $\xi_\varsigma^2+\eta_\varsigma^2=2\kappa$. Index the amplitudes by slice and define
\[
\Theta=\ii\,\frac{x_1}{x_0}
\]
when the two slices are joined by an edge of $\Gamma$ at $a$ or $b$.

\begin{lemma}\label{lem:theta}
Suppose $\Theta=1$. Then on the union of the two slices
\[
D=\xi_0\,\gam_{ab}-\eta_0\,\eps_v\gam_{ab}.
\]
The second term vanishes if and only if $y_0=-\ii x_0$, that is $x_0=\pm\sqrt\kappa\,e^{\ii\pi/4}$. At such a point
\[
\Zh_{ab}^2=\frac{F_v}8\,S_{av}S_{vb},\qquad \Zh_{ba}=0,
\]
and under $x\mapsto e^{2t}x$, $y\mapsto e^{-2t}y$ the derivative of $\xi_0$ vanishes while $d\eta_0/dt=2\ii\xi_0$. If $\Theta=-1$ the same holds with the roles of $(a,b)$ and $(b,a)$ exchanged throughout and with $t$ replaced by $-t$.
\end{lemma}
\begin{proof}
$\Theta=1$ means $x_1=-\ii x_0$ and $y_1=\ii y_0$. Substituting gives $\xi_1=\xi_0$ and $\eta_1=-\eta_0$, and $\eta_0(-1)^\varsigma\gam_{ba}=-\eta_0\eps_v\gam_{ab}$ by \eqref{eq:compl}. The equation $\eta_0=0$ reads $(1+\ii)x_0=-(1-\ii)y_0$. Then $\xi_0=(1-\ii)x_0$ and $x_0^2=\ii\kappa$, so $\Zh_{ab}^2=-\xi_0^2=-2\kappa=2KK'S_{av}S_{vb}$. Differentiating, $d\xi_0/dt=(1-\ii)x_0-(1+\ii)y_0=0$ and $d\eta_0/dt=(1+\ii)x_0-(1-\ii)y_0=2(1+\ii)x_0$. For $\Theta=-1$ apply this to the reversed cherry $(b,v,a)$, whose amplitudes are $(-y,-x)$ and whose invariant is $-1/\Theta$.
\end{proof}

In words: when $\Theta=\pm1$ the whole alternating term, mean and residual alike, lies in one chirality for every value of the holonomy. For other $\Theta$ an isolated cherry can still be solved, by taking $x_1=y_0$, but its residual then mixes both chiralities.

\subsection{Locking}
Throughout this subsection the phases satisfy \eqref{eq:square}.

\begin{lemma}\label{lem:disj}
If $g$ is an edge of $\Gamma$ disjoint from $\{a,v,b\}$, then $x(c^g)=x(c)$.
\end{lemma}
\begin{proof}
The ratio of the two holonomies is the product of the four square holonomies \eqref{eq:square} along the loop. The loop traverses $e$ once with $p_e=0$ and once with $p_e=1$, and likewise $f$, so the product is $(-1)^{2p_g}=1$.
\end{proof}

\begin{theorem}[locking]\label{thm:lock}
Let $a-v-b-d$ be a path in $\Gamma$ and $A=(a,v,b)$, $B=(v,b,d)$ its two cherries. Fix the bits outside these four axes and let $\pi\in\{0,1\}$ be the parity of $c_a+c_v+c_b+c_d$. Then
\[
\Theta_A\Theta_B=1\ \text{ if }\pi=0,\qquad \Theta_A=\Theta_B\ \text{ if }\pi=1 .
\]
\end{theorem}
\begin{proof}
Put $e=\{a,v\}$, $f=\{v,b\}$, $g=\{b,d\}$. The eight vertices and twelve arrows form the $1$-skeleton of a $3$-cube whose six faces are the two slices of $A$, the two slices of $B$ and the two squares spanned by $e$ and $g$. The weights $w$ cancel in $\Theta$, so only holonomies matter.

On an arrow along $f$, the forward loop of $A$ raises $c_v$ and that of $B$ lowers $c_b$. They run in opposite directions if $p_f=0$ and in the same direction if $p_f=1$. The slices containing that arrow satisfy $\varsigma_A+\varsigma_B\equiv\pi+p_f$. Orient the four loops by $o(A_0)=o(B_\pi)=+1$ and $o(A_1)=o(B_{1-\pi})=-1$. Then the contributions cancel on all four arrows along $f$. Each remaining arrow occurs once, so the resulting $1$-cycle is the sum of the boundaries of the two $(e,g)$-squares, each with some orientation. On such a square $p_e+p_g\equiv\pi$, and by \eqref{eq:square} the product of the two holonomies is $-1$ for $\pi=0$ and $+1$ for $\pi=1$.

For $\pi=0$ this reads $(x_{A,0}/x_{A,1})(x_{B,0}/x_{B,1})=-1$, that is $-\!1/(\Theta_A\Theta_B)=-1$. For $\pi=1$ it reads $(x_{A,0}/x_{A,1})(x_{B,1}/x_{B,0})=1$.
\end{proof}

\begin{corollary}\label{cor:lock}
Let $\Gamma$ contain a cycle of length $m\ge5$. For every solution of \eqref{eq:square} the invariants $\Theta_v$ of the cherries $(v-1,v,v+1)$ along the cycle do not depend on the remaining bits on the cycle and are equal to one common value $\Theta\in\{1,-1\}$. In particular the phases cannot all lie in $\{\pm1\}$.
\end{corollary}
\begin{proof}
The edges of the cycle disjoint from a given cherry form a path through all remaining vertices of the cycle, so Lemma~\ref{lem:disj} gives independence. For four consecutive vertices both values of $\pi$ occur, whence $\Theta_v=\Theta_{v+1}$ and $\Theta_v\Theta_{v+1}=1$. Phases $\pm1$ would give $\Theta_v=\pm\ii$.
\end{proof}

\begin{remark}\label{rem:c4}
On $C_4$ itself only $\pi=0$ occurs. The relation $\Theta_A\Theta_B=1$ is compatible with $\Theta=\pm\ii$, which is why the real signs of \cite[\S10]{Q} exist. There each missing pair receives contributions from two cherries, and solvability does not require $\Theta=\pm1$.
\end{remark}

The two values of $\Theta$ are exchanged by complex conjugation of the phases, since $\ii\,\overline{x_1/x_0}=-\overline\Theta$. Since $\Theta$ is constant on connected components of the space of solutions, that space has at least two components, in accordance with the $2$-torsion found in $H_1(X_{C_n},\Z)$.

\subsection{Explicit phases on cycles}\label{sec:phases}
Number the vertices of $C_n$ by $0,\dots,n-1$ in tensor order. For $k<n-1$ let $F_k(c)=\sum_{i>k+1}c_i$ and $B_k(c)=\sum_{i<k}c_i$. Give the arrow out of $c$ along $\{k,k+1\}$ the phase $\exp(\ii\pi\phi_k(c)/4)$, where
\begin{equation}\label{eq:phases}
\phi_k(c)=\begin{cases}
2\bigl[F_k(c)(c_{k+1}-c_k)+B_k(c)\eps_{k+1}(c)\bigr]&k<n-1,\\
-\bigl(\sum_{0<i<n-1}c_i\bigr)\eps_0(c)&k=n-1.
\end{cases}
\end{equation}

\begin{proposition}\label{prop:phases}
For every $n\ge4$ these phases satisfy \eqref{eq:square}, and for $n\ge5$ they have $\Theta=1$. The conjugate phases have $\Theta=-1$.
\end{proposition}
\begin{proof}
Each $\phi_k$ changes sign modulo $8$ when edge $k$ is flipped. Write $u_k=(\eps_k+\eps_{k+1})/2$ and $w_k=(\eps_{k+1}-\eps_k)/2$, so that $c_{k+1}-c_k=w_k$ and flipping edge $k$ changes a partial count of ones by $-2u_k$. For $k+1<l<n-1$ the holonomy exponent $\phi_l(c^k)-\phi_l(c)-\phi_k(c^l)+\phi_k(c)$ equals
\[
-4u_k\eps_{l+1}+4u_lw_k .
\]
Modulo $8$ this is $0$ if $u_k=u_l=0$ and $4$ otherwise, as required. For $l=n-1$ and $1\le k\le n-3$ the exponent is
\[
2u_k\eps_0+2\eps_{n-1}w_k+2\eps_0\eps_{k+1}=4u_k\eps_0+2w_k(\eps_{n-1}+\eps_0),
\]
with the same property. To find $\Theta$ evaluate one cherry $(k-1,k,k+1)$ with $1\le k\le n-2$. In quarter turns, each one outside the cherry adds $2$ to the forward holonomy, and the three axes themselves contribute $2+\varsigma$. Hence $x_1/x_0=-\ii$.
\end{proof}

On $C_5$ there is a rotationally symmetric choice in fourth roots of unity: for the arrow along $\{k,k+1\}$ take
\begin{equation}\label{eq:penta}
\zeta=\ii^{\,\pm\eps_k\,(c_{k+2}-c_{k+4}+c_{k+2}c_{k+4})},
\end{equation}
indices modulo five. It satisfies \eqref{eq:square} by inspection of the twenty squares and has $\Theta=\pm1$.

\subsection{Moduli}
Multiplying every arrow along $\{k,k+1\}$ by $\exp(-t_k\eps_k)$ preserves \eqref{eq:square}, because the exponent is unchanged by flips of disjoint edges. It multiplies $x$ by $e^{2t_k}$ at the cherry centred at $k$ and leaves the other cherries fixed. By Corollary~\ref{cor:b1} the parameters $t\in\C^n$ exhaust the continuous moduli for $n\ge5$.

\begin{corollary}\label{cor:solve}
Let $n\ge5$, and let $S_{k,k+1}\ne0$ and $K_kK_k'\ne0$ for all $k$. For each value of $\Theta$ on $C_n$, the quartic equations are solvable, with exactly $2^n$ possible tuples of cherry holonomies. At each of them the derivative of the quartic obstruction in the moduli is an isomorphism onto $I_n\cap\bigoplus_{v}O_{\{v-1,v+1\}}$ (for $\Theta=1$) or onto its opposite (for $\Theta=-1$).
\end{corollary}
\begin{proof}
Every chord of length two is served by one cherry. Apply Corollary~\ref{cor:lock} and Lemma~\ref{lem:theta}; each $x_{v,0}$ takes one of two opposite values.
\end{proof}

\section{The pentagon}\label{sec:pentagon}

Take $n=5$ and $\Gamma=C_5$. Every pair of nonadjacent axes is a chord of length two, served by exactly one cherry. Write an element of $O_5$ as
\[
\sum_{v\in\Z/5}\bigl(A_v\,\eps_v\gam_{v-1,v+1}+B_v\,\eps_v\gam_{v+1,v-1}\bigr)u_{v-1}u_{v+1}.
\]

\begin{proposition}\label{prop:ten}
The quadratic traces on $O_5$ span the space of the ten monomials $A_vB_{v+1}$ and $B_vA_{v+1}$, $v\in\Z/5$.
\end{proposition}
\begin{proof}
Two chords of the pentagon are disjoint exactly when their centres are adjacent, and then they cross. Apply Theorem~\ref{thm:chords}(b). In the proof of Proposition~\ref{prop:branch}, reversing both orientations moves a surviving product from one common branch to the other. The two values of the fifth bit therefore weight $A_vB_{v+1}$ and $B_vA_{v+1}$ with opposite relative signs, and the two traces are independent.
\end{proof}

Ten is the largest number of independent quadratic traces available for a secant class on a fivefold \cite[\S5.1]{lift}.

\begin{center}
\begin{tikzpicture}[scale=1.3,every node/.style={font=\small}]
\foreach \k in {0,...,4}{\coordinate (p\k) at ({90+72*\k}:1.4);}
\draw[very thick,marine] (p0)--(p1)--(p2)--(p3)--(p4)--cycle;
\foreach \a/\b in {0/2,1/3,2/4,3/0,4/1}{\draw[teal,thick,-{stealth},shorten >=6pt,shorten <=6pt] (p\a)--(p\b);}
\foreach \k in {0,...,4}{\fill[marine] (p\k) circle (2.2pt); \node at ({90+72*\k}:1.68) {$E_\k$};}
\node[right,align=left,text width=7.2cm] at (2.3,0) {Active edges in dark blue. Each chord carries the residual $\eps_v\gam_{v-1,v+1}$ produced at its centre $v$. Arrows show the common orientation selected by $\Theta=1$. Crossing chords of equal orientation have vanishing trace.};
\end{tikzpicture}
\end{center}

\begin{theorem}\label{thm:pentagon}
Let $E_0,\dots,E_4$ be arbitrary elliptic curves and $\Theta\in\{1,-1\}$. Let $Z^{(2)}\in M_5(\C)$ be supported on the diagonal and on the edges of $C_5$, with $S_{k,k+1}\ne0$ for all $k$. Let $\delta$ be a solution of the quartic equations as in Corollary~\ref{cor:solve}. Then there are a harmonic input $b(s)=s\delta+O(s^3)$ in odd powers of $s$, supported on the arrows of $C_5$, and a period series $Z(s)=s^2Z^{(2)}+s^4Z^{(4)}+\cdots$ in even powers, such that the transferred curvature vanishes identically. For $\Theta=1$ the entries of $Z^{(4)}$ on the chords satisfy
\begin{equation}\label{eq:lead}
\Zh_{v-1,v+1}^2=\frac{F_v}{8}\,S_{v-1,v}\,S_{v,v+1},\qquad \Zh_{v+1,v-1}=0,
\end{equation}
where $\Zh_{ab}=Z^{(4)}_{ab}-2K_v''Z^{(2)}_{av}Z^{(2)}_{vb}$. For $\Theta=-1$ all indices are transposed.
\end{theorem}
\begin{proof}
We follow the induction of \cite[\S10.3]{Q}. Seek the input in the form $s\,\delta(t(s))+\sum_{j\ge3,\ \rm odd}s^jb_j$, where $t(s)\in s^2\C^5[[s^2]]$ deforms the moduli and the $b_j$ are combinations of arrows of $C_5$. By Lemma~\ref{lem:select} only even orders matter and all outputs lie in the sector of Theorem~\ref{thm:decomp}.

\emph{Order four.} Below order four nothing happens beyond the primary equation, and at order four only the pure quartic term reaches the chords, because the operations of arity one and two are undeformed \cite[\S3.3]{Q}. By construction its class in $O_5$ vanishes. Cancel the means by $Z^{(4)}$; Lemma~\ref{lem:theta} gives \eqref{eq:lead}. Any terms on active edges are removed as after Theorem~\ref{thm:decomp}.

\emph{Clearing.} Suppose the curvature vanishes below an even order $N\ge6$. For the coefficient at order $N$, remove the terms on active edges and on matchings by a correction $b_{N-1}$; this is possible since $H^2(X_{C_5})=0$. Remove the coefficients of $\gam_{ab}$ and $\gam_{ba}$ on each chord by $Z^{(N)}$. What remains is a well-defined vector $r\in O_5$, realized by the cochain $R_N$.

\emph{Variation.} Before clearing, add $s^{N-4}\tau'$ to $t(s)$ for $\tau'\in\C^5$. The input changes first at order $N-3$. At order $N-2$ the change in curvature is $[\delta,\partial_t\delta\cdot\tau']=0$, the moduli being tangent to the solutions of the primary equation. At order $N$ the change on the chords is the derivative $T\tau'$ of the pure quartic term; products of $\partial_t\delta$ with $b_3$ land only on active edges and matchings. After clearing, the residual is $r+T\tau'$.

\emph{Isotropy.} Lemma~\ref{lem:trace} with $j=2$ gives $q(r+T\tau')=0$ for every quadratic trace $q$ and every $\tau'$. Hence $r$ is orthogonal to $\img T$. By Corollary~\ref{cor:solve}, $\img T=I_5$ or its opposite, and by Corollary~\ref{cor:max}, $r\in\img T$. Choose $\tau'$ with $r+T\tau'=0$ and clear the result.

The corrections introduced at stage $N$ have order at least $N-3$, so the process converges $s$-adically.
\end{proof}

\begin{corollary}\label{cor:dim15}
The fifteen entries of $Z^{(2)}$ may be taken algebraically independent over any fixed countable subfield of $\C$. No nonzero power series over that subfield in the fifteen active coordinates then vanishes on the arc.
\end{corollary}
\begin{proof}
All steps of the induction are solutions of linear equations with coefficients in the field generated by the entries of $Z^{(2)}$, the elliptic constants and finitely many square roots. The leading coefficients of the fifteen active coordinates are the independent entries themselves.
\end{proof}

\begin{remark}[comparison with the square]\label{rem:square}
On $C_4$ three of the five moduli survive the quartic equations and move the order-four periods, giving $12+3=15$ of $16$ dimensions. On $C_5$ the quartic equations use up all five moduli, and the count is $15$ of $25$. In exchange the solution is rigid and explicit, needs no normalization of the elliptic constants, and works for every choice of curves. Equations \eqref{eq:lead} are the analogue of the relation $\sum_iF_i\prod_{j\ne i}S_{ij}=0$ found for $C_4$ in \cite{hecke}.
\end{remark}

\begin{remark}[no upper bound]\label{rem:upper}
Inside the sector, the ten chord coordinates enter the linearized equations independently of all arrow variations, which suggests that the image has dimension exactly $15$. Turning this into an upper bound for the algebraic image, as in \cite{S16,T12}, requires averaging arbitrary primitives over a symmetry group fixing the solution. For odd cycles the inversion rule is not available in that form (\S\ref{sec:cube}), and we claim only the lower bound.
\end{remark}

\paragraph{Numerical confirmation.} The induction was carried out through order six in a numerical model of the Dolbeault complexes of five elliptic curves, including the insertions of $(K,D)$. The order-six residual before correction is of order one and lies in $I_5$ to $10^{-14}$; after one linear solve in the five moduli and clearing, the total curvature through order six is below $10^{-7}$ on a scale of $60$.

\section{From the fivefold to the tenfold}\label{sec:transport}

The passage from a formal solution on $X$ to algebraic cycles on $X\times X$ is carried out for $n=4$ in \cite[\S11]{Q} and examined line by line in \cite{transport}. We record what changes for general and in particular odd $n$.

\subsection{Duality and the kernel}
The transport takes a solution for $(K,D)$ on $F$ and one for $(K,-D)$ on a second factor. The second is the dual of the first: the dual of a right module over the Moyal algebra for $D$ is a right module over the opposite algebra, which is the Moyal algebra for $-D$, with the same $K$ and curvature of opposite sign \cite[\S11.8]{Q}, \cite[\S4]{transport}. The argument nowhere compares $F^\vee$ with $F$. For odd $n$ the summands $(M_c[t_c])^\vee=M_{\bar c}[-t_c]$ lie on the odd half of the cube, and $\ch F^\vee=\bar\alpha e^{\ii\theta}+\alpha e^{-\ii\theta}$.

The Weyl representation on the Poincar\'e kernel, the operator identities, coherence, perfection and algebraization in \cite[\S\S11.3--11.7]{Q} are written with $n\times n$ matrices and hold for all $n$. The output is a perfect complex $G$ on the deformation of $A=X\times X$ with graph matrix $\bigl(\begin{smallmatrix}K&D\\-D&K\end{smallmatrix}\bigr)$, a chart of dimension $n^2$ on the period domain of abelian $2n$-folds with the automorphism $J(x,z)=(-z,x)$ and polarization $\Theta_A=\theta_x+\theta_z$. As for $n=4$, doubling a Lagrangian in $H_1(X,\Q)$ shows that the Hermitian form is split; its discriminant is $(-1)^n$.

\subsection{The Chern character}
Let $\vol=\int_X\theta^n/n!$, let $P$ be the cross term of $\theta$, and $\Omega_\pm=\theta(z\pm\ii x)^n/n!$.

\begin{proposition}\label{prop:psi}
For every $n\ge1$ the normalized transform of $F\boxtimes F^\vee$ has character
\begin{multline*}
\Psi=e^{P_{xz}/2}\!\int_y\ch F(x+y)\,\ch F^\vee(y)\,e^{P_{yz}}\\
=\vol\Bigl[|\alpha|^2\bigl((2\ii)^ne^{\ii\Theta_A/2}+(-2\ii)^ne^{-\ii\Theta_A/2}\bigr)+(-1)^n\bigl(\alpha^2\Omega_++\bar\alpha^2\Omega_-\bigr)\Bigr].
\end{multline*}
Moreover $\int_A\Omega_+\Omega_-=(-4)^n\vol^2$.
\end{proposition}
\begin{proof}
The integral factors over the axes. On one axis, $\int_y\exp(\lambda\theta_y+P_{y,\ell})=\lambda\exp(-\theta_\ell/\lambda)$ and $\int_y\exp(P_{y,\ell})=-\theta_\ell$, the sign coming from $(p_yu_\ell)(p_\ell u_y)=-p_yu_y\,p_\ell u_\ell$. The terms $e^{\ii\epsilon\theta(x+y)}e^{\ii\epsilon\theta(y)}$ carry the coefficient $|\alpha|^2$ and give $(2\ii\epsilon)^ne^{\ii\epsilon\Theta_A/2}$ after normalization. The terms $e^{\ii\epsilon\theta(x+y)}e^{-\ii\epsilon\theta(y)}$ carry $\alpha^2$ or $\bar\alpha^2$ and give $(-1)^n\Omega_\epsilon$, as in \cite[\S2]{higher08}. On one axis $\theta(z+\ii x)\theta(z-\ii x)=-4\theta_x\theta_z$.
\end{proof}

For $n=4$ this is the formula of \cite[\S11.9]{Q}. For $n=5$,
\[
\Psi=\vol\bigl[-512\sin(\Theta_A/2)-8\ii(\Omega_+-\Omega_-)\bigr].
\]
The Weil component is nonzero in every dimension.

\subsection{Detection}\label{ssec:detect}
The classes $\Omega_\pm$ have cohomological degree $2n$, which is even for every $n$, so $\Omega_+\Omega_-=\Omega_-\Omega_+$ and the test of \cite[\S11.10]{Q} applies unchanged. With $g=1+2J$, the $2n+1$ eigenvalues $(1+2\ii)^j(1-2\ii)^{2n-j}$ of $g^*$ on $H^{2n}$ are distinct. Rational polynomials in $[2]^*$ and $g^*$ cut out a class $Z(G)$ in $K_0$ whose Chern character is the Weil component $w$ of $\ch_nG$, and $\chi_W(G)=\chi(Z(G)\otimes Z(G))=\int w^2$. For $n=5$ and the normalized class above, $\chi_W=2\cdot64\cdot(-1024)\vol^4$. In the integral model obtained after pulling back by $[2]$ \cite[\S11.7]{Q} this is multiplied by $4^{2n}$. Nonvanishing of $\chi_W$ persists in families, and one nonzero rational Weil class generates the plane under $g^*$.

\subsection{Consequence}

\begin{theorem}\label{thm:tenfold}
Grant the transport and algebraization of \cite[\S11]{Q}. Let $\cS$ be a fine moduli space, of dimension $25$, of principally polarized abelian tenfolds of split Weil type for $\Q(\ii)$ containing $o=(X\times X,\Theta_A,J)$. There is an irreducible closed subvariety $Y\subset\cS$ through $o$, of dimension at least $15$, such that
\begin{enumerate}[label=(\roman*)]
\item the Weil classes are algebraic on $A_y$ for all $y$ in a dense open subset of $Y$;
\item for very general $y\in Y$ the Hodge group of $A_y$ is the full special unitary group $\SU(5,5)$, and every rational Hodge class on every power of $A_y$ is algebraic.
\end{enumerate}
\end{theorem}
\begin{proof}
This is \cite[\S11.11--11.12]{Q} and \cite[\S\S7--9]{transport} with $4$ replaced by $5$. Choose a countable algebraically closed field of definition $k_0$ containing the structure constants of the model, and embed the coefficients of the solution of Theorem~\ref{thm:pentagon} into $\C$ so that the fifteen leading entries stay independent over $k_0$. Let $Y_0$ be the closure over $k_0$ of the image of the arc. Fifteen functions in $\cO(\cS_0)$ with the corresponding differentials have independent leading coefficients on the arc, so $\dim Y_0\ge15$. The complex $G$ over $\C((s))$ descends to a finitely generated algebra over $k_0(Y_0)$ and spreads over a dense open set with $\chi_W\ne0$. The matrix units $E_{kk}$ and $E_{k,k\pm1}$ together with their conjugates generate $\mathfrak{sl}_{10}$, so a very general leading term forces the full Hodge group. For such a member the invariants of $\SL_{10}$ in the cohomology of $A_y^r$ are generated by divisors and pullbacks of Weil classes \cite[Thm.~1.8]{Milne}, \cite[\S9.2]{transport}; compare \cite[pp.~8, 11]{AT}.
\end{proof}

As in \cite[p.~11]{AT}, the same holds for products of pairwise nonisogenous such members and, granting \cite{CM}, after adjoining CM abelian varieties. The locus $Y$ has codimension up to ten. By \S\ref{sec:transfer} a locus of this size in the tenfold domain yields nothing on a whole domain of smaller dimension.

\section{Longer cycles: a transfer law}\label{sec:ladder}

\subsection{The two obstacles beyond the pentagon}\label{ssec:obstacles}
Let $n\ge6$ and start from a solution of Corollary~\ref{cor:solve} with $\Theta=1$. The image $I'$ of the $n$ moduli is the part of $I_n$ supported on chords of length two. Its orthogonal complement for the quadratic traces is still all of $I_n$, because the witness in the proof of Corollary~\ref{cor:max} has length two. Each longer chord therefore contributes one direction that the moduli do not reach. In addition $H^2(X_{C_n})\ne0$.

Both obstacles are realized. In the full transferred curvature at order six, with insertions of $(K,D)$, computed for random generic $Z$ on $C_6$ and $C_7$, nonzero residuals appear on the chords of length three, all of them in $I_n$, and the matching terms have nonzero class in $H^2(X_{C_n})$.

So the chirality imposed by locking persists beyond the quartic term. This section describes how.

\subsection{Doubled paths}
Let $a=a_0-a_1-\dots-a_m=b$ be a path along $C_n$ with $m<n-1$, and consider the pure operation of order $2m$ on words using each edge of the path exactly twice. This is the lowest-order contribution to the chord $\{a,b\}$. The endpoints are visited twice and output $u_a$, $u_b$; each interior axis is visited four times and contributes one of the local constants $F,G$ of \cite[\S4.3]{Q}, exactly as in the analysis of doubled paths of length three in \cite{star5}.

For such a word starting at $c$ and an interior axis $a_k$, let $h_k\in\{-1,0,1\}$ be half the number of times $c_{a_k}$ is raised along the edge $\{a_k,a_{k+1}\}$ minus half the number of times it is lowered there. Thus $h_k=\pm1$ means that the two edges at $a_k$ alternate, in the forward or backward sense of \S\ref{sec:cherry}, and $h_k=0$ that they nest or follow one another. Group the words by $h=(h_1,\dots,h_{m-1})$ and let $D_h(c)$ be the partial sum.

Attach to the $k$-th edge the numbers $z_k=Z_{a_ka_{k+1}}$, $\bar z_k=Z_{a_{k+1}a_k}$, and to the interior axis $a_k$ the data of its cherry at a fixed base point $c=0$: $N_k=2K''_k$, $X_k=-\ii x_k$, $Y_k=-\ii y_k$. Put $h_0=h_m=0$ and
\[
C_h=\prod_{k=1}^{m-1}V_k(h_k)\prod_{k=0}^{m-1}E_k(h_k,h_{k+1}),\qquad
V_k(0)=N_k,\ V_k(1)=X_k,\ V_k(-1)=Y_k,
\]
\[
E_k(s,t)=\begin{cases}
z_k&s=t=0,\\
1&\text{exactly one of }s,t\text{ is }0,\\
(z_k-\bar z_k)^{-1}&s=t\ne0,\\
(z_k+\bar z_k)^{-1}&s=-t\ne0.
\end{cases}
\]

\begin{conjecture}[transfer law]\label{conj:law}
Let the phases on $C_n$ be \eqref{eq:phases} deformed by arbitrary moduli, so that $\Theta=1$, and let $Z$ be arbitrary with $z_k^2\ne\bar z_k^2$ for all $k$. For $h\ne0$,
\[
D_h(c)=\ii\,C_h\;\ii^{-\sum_kh_kc_{a_k}}\,\gam_{ab}(c),
\]
and $D_0(c)=\ii\,C_0\,\gam_{ab}(c)-\ii\bigl(\prod_kN_k\prod_k\bar z_k\bigr)\gam_{ba}(c)$.
\end{conjecture}

For $m=2$ this is Lemmas~\ref{lem:cherry} and~\ref{lem:theta}. The denominators in $E_k$ remove the loop weights counted twice in $X_kX_{k+1}$: when $h_k=h_{k+1}\ne0$ both traversals of the shared edge are swaps, so the unused jump weight $w_0^2=\ii(z_k-\bar z_k)$ has to go.

\begin{proposition}\label{prop:cert}
Conjecture~\ref{conj:law} holds for $m=3$ and $m=4$ on an interior path of $C_7$, respectively $C_8$, with the phases \eqref{eq:phases}, for all values of the weights and for arbitrary local constants $F,G$ symmetric in their two arguments.
\end{proposition}
\begin{proof}[Computer-assisted proof]
We enumerate all $90$, respectively $2520$, words and all plane binary trees, track for each axis the state of the local contraction, and record every surviving term as an integer multiple of a monomial in the constants $F,G$, the weights $w_{e,p}$ and a fourth root of unity. For each of the $16$, respectively $32$, configurations of the bits on the path and each class $h$, the resulting Laurent polynomial coincides with the one predicted. This gives $144$ and $864$ polynomial identities. Only the symmetry of $F$ and $G$ under exchange of their arguments is used.
\end{proof}

The modulus $t_k$ multiplies every word in class $h$ by $e^{2t_kh_k}$, on both sides of the law. Beyond the certificate, the law was confirmed numerically for $m=5,6$, for paths crossing the seam of \eqref{eq:phases}, for reversed orders of the tensor contraction, and against the full order-six curvature on $C_7$ including insertions, which it reproduces exactly on every chord of length three. On $C_6$ the two paths of length three join the same endpoints and walks around the whole cycle also contribute; the sum differs from the prediction but remains in $I_6$.

\subsection{Two strands}
The law has a more transparent form. For each edge choose square roots $\mathsf a_k^2=(z_k+\bar z_k)/2=k_e$ and $\mathsf b_k^2=(z_k-\bar z_k)/2=\ii d_e$, and put
\[
g_k=\begin{pmatrix}\mathsf a_k&\mathsf b_k\\ \mathsf b_k&\mathsf a_k\end{pmatrix},\qquad \sqrt{S_k}=2\mathsf a_k\mathsf b_k .
\]
Let $|{+}\rangle,|{-}\rangle$ be the basis of $\C^2$ and $|\mathrm m\rangle=(|{+}{-}\rangle+|{-}{+}\rangle)/\sqrt2$.

\begin{proposition}\label{prop:strands}
$\sum_hC_h=\langle\mathrm m|\,(g_{m-1}^{\otimes2})\Lambda_{m-1}\cdots\Lambda_1(g_0^{\otimes2})\,|\mathrm m\rangle$, where $\Lambda_k$ is diagonal with entries $2X_k/\sqrt{S_{k-1}S_k}$ on $|{+}{+}\rangle$, $2Y_k/\sqrt{S_{k-1}S_k}$ on $|{-}{-}\rangle$ and $N_k$ on the mixed states. Replacing $|\mathrm m\rangle$ by its antisymmetric counterpart gives $\prod N_k\prod\bar z_k$.
\end{proposition}
\begin{proof}
On the symmetric square, $g^{\otimes2}$ sends $|\mathrm m\rangle$ to $z|\mathrm m\rangle+\sqrt{S/2}(|{+}{+}\rangle+|{-}{-}\rangle)$ and acts on $(|{+}{+}\rangle,|{-}{-}\rangle)$ by $\frac12\bigl(\begin{smallmatrix}z+\bar z&z-\bar z\\ z-\bar z&z+\bar z\end{smallmatrix}\bigr)$. Rescaling the state $|{\pm}{\pm}\rangle$ between consecutive factors by $\sqrt{S/2}$ on each side turns this into $E_k$. The antisymmetric line has eigenvalue $\det g=\bar z$.
\end{proof}

The two strands can be read off the words themselves. Regard each traversal of an edge as a step of a walker: a swap moves the walker along the path, a jump reverses its direction. Pair the two traversals of every edge into two walkers. At an interior axis the directions of arrival and departure match, both walkers run the same way when $h_k=\pm1$ and opposite ways when $h_k=0$, and the number of jumps on each edge in the class $h$ is exactly the number of strand flips prescribed by $g_k^{\otimes2}$. We have no conceptual derivation of the law from this picture. The purely passive part $\prod N_k\prod z_k$ is the corresponding term of $Z(1-\operatorname{diag}(N)Z)^{-1}$, in agreement with the change of de Rham complement of \cite{hecke}.

\subsection{The law at a solution}
For $h_k=\pm1$ expand $\ii^{-h_kc}=\frac{1-h_k\ii}2-\frac{1+h_k\ii}2\eps_{a_k}$. At a solution of the quartic equations $X_k=\ii Y_k$. Put $\rho_k=(1+\ii)Y_k/\sqrt{S_{k-1}S_k}$, so that $\rho_k^2=F_{a_k}/8$.

\begin{proposition}\label{prop:solved}
Assume Conjecture~\ref{conj:law} and $X_k=\ii Y_k$ for all $k$. In $\Delta Z$ units, the coefficient of $\eps_T\gam_{ab}$ in the output of the doubled path is the $(0,0)$ entry of $M_{m-1}\Lambda_{m-1}\cdots\Lambda_1M_0$ acting on states $(0,\mathsf p,\mathsf q)$, where
\[
M_k=\begin{pmatrix}z_k&\sqrt{S_k}&0\\ \sqrt{S_k}&z_k&0\\0&0&\bar z_k\end{pmatrix},\qquad
\Lambda_k=\begin{cases}\operatorname{diag}(N_k,\rho_k,\rho_k)&a_k\notin T,\\[2pt]
-\ii\rho_k\begin{pmatrix}0&0&0\\0&0&1\\0&1&0\end{pmatrix}&a_k\in T.\end{cases}
\]
In particular only $T$ of even cardinality occur. For $m=3$ the residual is $-\rho_1\rho_2\,\bar z_1\sqrt{S_0S_2}$.
\end{proposition}
\begin{proof}
Rotate $(|{+}{+}\rangle,|{-}{-}\rangle)$ to the sum $\mathsf p$ and difference $\mathsf q$. The edge operator becomes $M_k$. With $X=\ii Y$ the constant parts of the two expansions agree and the coefficients of $\eps$ are opposite, equal to $\mp\ii$ times the constant part.
\end{proof}

Every residual excursion passes through the state $\mathsf q$, which crosses edges with the reverse weight $\bar z$. For $m\ge4$ some of these excursions, such as $T=\{a_1,a_2\}$, are not of the closed form $\eps_{\{a_1,\dots,a_{m-1}\}}$; on an actual cycle they must cancel against other contributions at the same order, since the total is closed. We have not examined this.

\subsection{Directed periods}
Call $Z$ \emph{directed} if $Z_{k+1,k}=0\ne Z_{k,k+1}$ for all $k$. Then $\mu_{k,k+1}=-\ii Z_{k,k+1}\gam_{k,k+1}$ and both weights on each edge remain nonzero.

\begin{proposition}\label{prop:directed}
\begin{enumerate}[label=(\alph*)]
\item Under Conjecture~\ref{conj:law}, for directed $Z$ and $\Theta=1$ the output of every doubled path running in the direction of $Z$ at a solution of the quartic equations is a pure multiple of $\gam_{ab}$.
\item The matrices supported on the diagonal and on the entries $(k,k+1)$, together with their conjugates in $\mathfrak{su}(n,n)$, generate $\mathfrak{sl}_{2n}$. Hence the Hodge group criterion applies to very general directed leading terms.
\end{enumerate}
\end{proposition}
\begin{proof}
(a) $\bar z_k=0$ kills every excursion through $\mathsf q$ and the reverse term. (b) The triple product $[[U(A),L(B)],U(C)]=U(ABC+CBA)$ of \cite[\S11.11]{Q} with $(E_{k,k+1},E_{k+1,k+1},E_{k+1,k+2})$ produces $E_{k,k+2}$, and going around the cycle produces all matrix units.
\end{proof}

The evidence goes somewhat further than the conjecture.
\begin{itemize}
\item In the full order-six computation with insertions on $C_6$ and $C_7$ for directed $Z$, all residuals on all chords and the class in $H^2(X_{C_n})$ vanish to $10^{-13}$. On $C_6$ this includes the walks around the cycle.
\item For a single cherry with directed $Z$ and $\Theta=\pm1$, the pure output at order eight stays in the chirality selected by $\Theta$, also away from the solution, and so does the output with insertions of $K$ through order ten. With generic $Z$, or with the two edges directed against each other, both chiralities appear at order eight.
\item On open directed paths of length three and four inside $C_8$, the pure order-eight output on every chord is a combination of terms $\eps_T\gam_{ab}$ with $a<b$ and $T$ inside the path.
\end{itemize}

These are experiments on a few instances. Higher pure terms depend on the order of the tensor contraction when lower orders are left unsolved, and our implementation includes insertions of the star product only to first order in each product. We regard the following only as a plausible guess: for directed periods on $C_n$, all obstructions at all orders lie in $I_n$, and those on long chords vanish or can be absorbed. Even a complete solution in this regime would give $2n$ dimensions, far below what \S\ref{sec:transfer} requires for global consequences. Its interest is structural. A grading in which the $k$-th axis has weight $k$ assigns weight $-1$ to every directed entry along a path, which hints at a hidden equivariance of the chiral calculus under partial Fourier transforms.

\parthead{II}{Other imaginary quadratic fields}
\section{Eisenstein and other fields}\label{sec:fields}

This section summarizes the supplementary note \cite{Nfields}, which contains the proofs and the computations. Let $K=\Q(\sqrt{-q})$ with $q$ squarefree. The short answer is that the primary equation and the transport extend to every $K$, that the combinatorics of the scalar half cube is special to $\Q(\ii)$, and that we found no lift beyond the primary equation for any other field.

\subsection{Seeds with two slopes}
A seed is now $F=\bigoplus_vM_v^{\oplus m_v}[t_v]$ with $M_v=\boxtimes_iL_i^{\lambda_i(v)}$ and $\ch F=\operatorname{Tr}_{K/\Q}(\gamma e^{\sum\zeta_i\theta_i})\ne0$, where $\zeta_i=\rho_i+\sigma_i\sqrt{-q}$. In centred coordinates $l_i=(\lambda_i-\rho_i)/\sigma_i$ the curvature for a deformation $(\kappa,\Pi)\in\operatorname{Sym}_n\times\bigwedge^2$ is $\kappa_{ij}(l_j-l_i)+\Pi_{ij}(q+l_il_j)$ \cite[Lemma~4.5]{abobj}.

If axis $i$ uses just two slopes $a_i<a_i+d_i$, then $e^{\zeta_i\theta_i}$ is proportional to $e^{a_i\theta_i}+r_ie^{(a_i+d_i)\theta_i}$ with $r_i=(\zeta_i-a_i)/(a_i+d_i-\zeta_i)\in K$, and the signed multiplicities on $\{0,1\}^n$ are the functions $m(c)=\operatorname{Tr}(\alpha\prod_{c_i=1}r_i)$. For $n\ge3$ such a function is supported on one parity class if and only if every $r_i$ lies in $\sqrt{-q}\,\Q_{>0}$ and $\alpha$ is real or purely imaginary \cite[Lemma~3.1]{Nfields}; compare \cite[\S2]{higher08}. Then $|m(c)|$ is proportional to $\prod_{c_i=1}|r_i|$ and the signs are those of the half-cube shifts. This is the \emph{weighted half cube}.

\subsection{The primary equation}

\begin{theorem}[{\cite[Thms.~2.1, 2.3]{Nfields}}]\label{thm:weighted}
Let $F$ be a weighted half cube for $K$ and suppose enough Serre-dual channels are available on each axis.
\begin{enumerate}[label=(\alph*)]
\item If every component of the disjointness relation on a set $E$ of edges is a matching, in particular for every $E$ when $n\le4$, the primary equation $\delta^2=-\ev_F(\xi)$ has a solution affine linear in $\xi$ on all directions carried by $E$.
\item For every $n$, every forest $E$ and $|r_i|^2\in\{q,1/q\}$, the same holds on the directions carried by $E$; for a spanning tree there are $3n-2$ of them.
\end{enumerate}
\end{theorem}
\begin{proof}[Sketch]
Between multiplicity spaces of dimensions $a$ and $b$, split a transportation plan on the $a\times b$ grid into partial bijections, one channel pair each, so that the loop composites are $1/a$ and $1/b$ times the identity. The conservation of the flux $\pm|m|\mu$ along each transition makes this consistent. In (a) the spaces over an orbit of a matching factor as a tensor product, one factor per edge, and the Koszul signs are corrected orbit by orbit. In (b) the factorization is a tree tensor network in which each tree edge carries the parity of the weight below it; the correcting signs are found by expanding $1+p_ep_f$ in these coordinates.
\end{proof}

For $n=4$, $r_i=\sqrt{-q}$ and the odd class, the seed has four simple vertices and four of multiplicity $q$. With $q=3$ this is $16$ summands and needs slope gap $d=6$ for all sixteen directions, or $d=4$ on a four-cycle. All $n^2$ directions remain open for $n\ge5$.

\subsection{Why multiplicities grow}

\begin{theorem}[{\cite[Thms.~3.2, 3.4, 3.5]{Nfields}}]\label{thm:mult}
Consider seeds with two slopes per axis, $n\ge3$.
\begin{enumerate}[label=(\alph*)]
\item If $q=p$ is prime, the least total multiplicity of a weighted half cube is $\sum_{k\ \rm odd}\binom nkp^{(k-1)/2}$. For every $q$ it is at least $2^{n-1}q^{(n-2)/4}$.
\item Multiplicities in $\{-1,0,1\}$, with arbitrary support and ratios, occur only for $q\in\{1,3,7\}$ if $n=3$ and only for $q\in\{1,3\}$ if $n\ge4$.
\item If $|m|\le B$, at most $(2B+1)^2$ of the ratios $r_i$ have infinite order. Hence outside $\Q(\ii)$ and $\Q(\sqrt{-3})$ one has $\max|m|\ge(\sqrt n-1)/2$.
\end{enumerate}
\end{theorem}
\begin{proof}[Sketch]
(a) The $p$-adic valuation of $|r_i|^2$ is odd, so after orienting each axis $v_p|m(c)|\ge\fl{k(c)/2}$. (b) On a three-dimensional face the ratios are recovered from the pencil of $2\times2$ slices, whose determinants $-4|\alpha r_S|^2\operatorname{Im}r_i\operatorname{Im}r_j$ are negative; enumerate. (c) The $2^{n-1}$ numbers $m(c^i)-\bar r_im(c)$ are proportional to subset products of the $r_k$ and take at most $(2B+1)^2$ values, while $t$ elements of infinite order have more than $t$ distinct subset products.
\end{proof}

For $q=3$ the minimal weighted half cubes have $6,16,44,120$ summands for $n=3,\dots,6$. A further rigidity statement \cite[Thm.~4.2]{Nfields} shows that exactly factorized multiplicity functions with half-cube signs, even with more than two slopes per axis, force $K=\Q(\ii)$.

\subsection{Unit Eisenstein seeds}
The classification singles out $\Q(\sqrt{-3})$ as the only other field in which scalar seeds exist in all dimensions. Take slopes $0,1$ and $r=\omega$ or $r=\zeta_6$. There are six sign patterns in $\{-1,0,1\}$, for example $(0,1,-1,0,1)$ at $n=4$. Each admits exactly one symmetric choice of shifts compatible with two-step returns, and returns across a single axis are indispensable.

At $n=3$, allowing every component of $\Ext^1(F,F)$, numerical solutions of the primary equation were found in all nine directions for all six patterns. At the solutions examined the cohomology of $(\Ext^\bullet,\ad\delta)$ has dimensions $(1,6,6,1)$, the profile of a semiregular secant object. This is evidence only, and split sixfolds are known for all $K$ \cite{M1}. At $n=4$ these seeds have $\chi(F,F)=6$, the least possible value, but $\dim\Ext^\bullet=(23,156,272,156,23)$ or $(18,129,228,129,18)$, and no solution was found.

\subsection{Higher orders}
Two attempts were made on the four-cycle at $n=4$ \cite[\S5]{Nfields}.
\begin{itemize}
\item For $q=2$ with several channels per edge, the traces of the quartic term behave as in the Gaussian case and can be solved. The term also has traceless $2\times2$ parts, $24$ unknowns against $12$ available gauge parameters, which neither ambient nor active corrections reach.
\item For odd primes $q$, a Heisenberg group acting irreducibly on each multiplicity space makes every invariant arrow space one-dimensional and every diagonal term scalar, and removes the cubic term. The four diagonal quartic unknowns were solved numerically. But inversion then acts only globally, and words visiting two axes three times produce a nonexact quartic class on four-flip blocks.
\end{itemize}
Both findings rest on a small number of numerical instances.

\subsection{Transport for general \texorpdfstring{$K$}{K}}

\begin{proposition}[{\cite[\S7]{Nfields}}]\label{prop:gentransport}
Let all axes share $\zeta=\rho+s$ with $s^2=-Q\in-q\,\Q^{\times2}$, and $N=\rho^2+Q$. Give the source the parameters $(K_1,\Pi,B_1)=(\kappa-\rho\Pi,\Pi,N\Pi)$ and the second factor its dual. With the same kernel as in \cite[\S11]{Q} and target chart
\[
T=\begin{pmatrix}\kappa-\rho\Pi&N\Pi\\-\Pi&\kappa+\rho\Pi\end{pmatrix},
\]
all operator identities hold. The target $X\times X$ carries $J(x,z)=(\rho x+z,-Nx-\rho z)$, $J^2=-Q$, and the polarization $\theta(z+\rho x)+Q\theta_x$; it is of split Weil type for $K$, and these $T$ fill the $n^2$-dimensional chart. The transported character has Weil component $\pm\vol\,(\gamma^2\Omega_\zeta+\bar\gamma^2\Omega_{\bar\zeta})$. Detection and the Hodge group criterion carry over.
\end{proposition}

Finally, Weil classes for one field do not help another. On a general $K$-Weil variety, classes generated by tensor operations from divisors, CM classes and determinant classes for CM fields not containing $K$ are invariant under the norm-one torus of $K$ \cite[Prop.~8.1]{Nfields}, \cite[Var.~4.1$'$]{Ntransfer}. Known Eisenstein secant sheaves on Jacobians of genus five and six \cite[Prop.~5.1]{r131} come without control of higher obstructions.

\parthead{III}{How far partial results reach}
\section{Completion transfer in any codimension}\label{sec:transfer}

The constructions of Part~I, like those of \cite{Q,T12}, produce loci of positive codimension. According to \cite[Thm.~B]{r67}, algebraic Weil classes along a hypersurface in the domain of $K$-Weil $2m$-folds imply them on all $K$-Weil $(2m-2)$-folds of every discriminant: one completes the target by a variable Weil surface and moves the sum into the hypersurface. This section, drawn from \cite{Ntransfer}, determines exactly how much codimension such completions absorb. The argument below contains the case of codimension one.

\subsection{The criterion}
Let $(V,h)$ be a $K$-Hermitian space of signature $(P,Q)$ and $D(h)$ its domain, of dimension $PQ$, with $T_zD=\Hom(\mathsf P,\mathsf Q)$. We say that $\det A$ is \emph{supplied} if the determinant line of the $K$-eigenspace of $H^1(A)$ is CM-supplied in the sense of \cite[\S2.1]{W}; for $p=q$ this means that the Weil classes are algebraic. Supply is multiplicative and cancellative for orthogonal sums \cite[Lemmas~2.2, 3.3]{W}. By \cite[Lemma~3.3]{W} it is available at every period for all signatures with $p,q\le3$ and $p+q<6$, and for split $(3,3)$.

A \emph{completion type} for a target of signature $(p,q)$ is a list $\tau=((a_i,b_i))$ of auxiliary signatures fitting into $(P-p,Q-q)$, the rest being filled by CM lines. It is admissible if $\det$ is supplied on the whole of suitable auxiliary domains $D(h_i)$ and the orthogonal sum is isometric to $(V,h)$. Write $D_S=\prod D(h_i)$ and $\mathsf B_\tau=\bigoplus_i\Hom(\mathsf P_i,\mathsf Q_i)\subset T_zD$. For a subspace $N\subset T_zD^*$ define the \emph{compression rank}
\[
\rho_\tau(N)=\max_g\ \rk\bigl(N\to(g\,\mathsf B_\tau)^*\bigr),\qquad g\in\GL(\mathsf P)\times\GL(\mathsf Q).
\]

\begin{theorem}\label{thm:crit}
Let $Z\subset D(h)$ be a nonempty complex submanifold of codimension $c$ along which $\det$ is supplied, with conormal spaces $N_z$. If $\tau$ is admissible for a target $A$ and $\rho_\tau(N_z)=c$ at one point, then $\det A$ is supplied. The condition holds if and only if for some real translate the intersection of $Z$ with $\{a_0\}\times D_S$ has the expected dimension $\dim D_S-c$ somewhere.
\end{theorem}
\begin{proof}
Move $\iota(a_0,s_0)$ to $z$ by $g\in U(h)(\R)$ and adjust by the stabilizer of $z$, whose complexification is $\GL(\mathsf P)\times\GL(\mathsf Q)$, so that $s\mapsto g\,\iota(a_0,s)$ is transverse to $Z$. Transversality persists for nearby $g$, and $U(h)(\Q)$ is dense in $U(h)(\R)$. A rational $g$ gives a $K$-linear isogeny between $A\times\prod S_i\times(\text{CM})$ and a member of $Z$; cancel the supplied determinants. For the converse, an intersection of expected dimension becomes an isolated zero on a $c$-dimensional slice of $D_S$, which survives perturbation, so the incidence variety projects onto an open set of $U(h)(\R)$ and some fibre map is a submersion.
\end{proof}

\subsection{Guaranteed and generic absorption}

\begin{theorem}\label{thm:absorb}
Let $\dim N=c$.
\begin{enumerate}[label=(\alph*)]
\item $\rho_\tau(N)\ge\min\bigl(c,\sum_i\min(a_i,b_i)\bigr)$. Equality occurs whenever $P\ge1$, all $a_i\ge b_i$ and $c\le Q$.
\item For $N$ in a dense Zariski-open set of the Grassmannian, $\rho_\tau(N)=\min(c,\sum_ia_ib_i)$.
\end{enumerate}
\end{theorem}
\begin{proof}
(a) Grow independent subspaces $\mathsf P_i'\subset\mathsf P$, $\mathsf Q_i'\subset\mathsf Q$ of equal size $j_i\le\min(a_i,b_i)$ on whose blocks $N$ restricts onto. While the total is below $c$, pick $M\ne0$ in the kernel and a pair $(x,y)$ outside the spans chosen so far with $M(x,y)\ne0$, and adjoin it to a block that can grow. For sharpness take $N=\varphi\otimes F_0$ with $\varphi\in\mathsf P^*$ and $F_0\subset\mathsf Q^*$. (b) $\rho_\tau$ is lower semicontinuous and is maximal on conormals spanned by distinct matrix entries inside $\mathsf B_\tau$.
\end{proof}

Thus without knowledge of the conormal, passing from $D(n,n)$ down to $D(n-k,n-k)$ tolerates codimension $k$, and $k$ Weil surfaces do as well as one Weil $2k$-fold. With a generic or certified conormal a single $2k$-fold tolerates $k^2$. If $\rho<c$ one still obtains a sublocus of codimension $c-\rho$ in the target domain. Every discriminant of the target is reached once some piece of the complement has adjustable discriminant, for instance a CM line or a surface \cite[\S\S2.4--2.5]{Ntransfer}.

The shape of the defect matters. Four missing entries in one row of the period matrix have $\rho_{2,2}=2$; a $2\times2$ block or four diagonal entries have $\rho_{2,2}=4$. Loci contained in a product sublocus $D(p_1,q_1)\times D(p_2,q_2)$ never transfer fully to a target of positive dimension, and the Siegel locus transfers fully only to surfaces \cite[Prop.~2.5]{Ntransfer}.

For an all-orders formal family $\varphi$ over $\C[[t_1,\dots,t_e]]$ carrying an effective detector, the algebraic closure $Y$ of its image has supplied determinant, and if the formal conormal $N_0=(d\varphi)^\perp$ over $\C((t_1,\dots,t_e))$ satisfies $\rho_\tau(N_0)=\dim N_0$, then so does the conormal of $Y$ \cite[Prop.~3.1]{Ntransfer}. A finite jet gives nothing.

\subsection{Consequences}
Granting \cite{CM,W,G}, the note \cite{Ntransfer} derives the following.
\begin{itemize}
\item From the cyclic covers $y^4=\prod_{i\le8}(x-b_i)$ and $y^6=\prod_{i\le12}(x-b_i)$, whose period maps are local isomorphisms onto ball quotients, and \cite[Lemma~3.4]{G}, determinants are supplied up to signature $(5,1)$ for $\Q(\ii)$ and $(9,1)$ for $\Q(\sqrt{-3})$.
\item Every abelian variety $A$ of dimension $g\le7$ with an action of $K$ is of standard type. The Hodge conjecture holds on all its powers provided the $K$-determinants are supplied for signatures $(3,3),(4,1)$ when $g\le6$ and $(3,3),(4,2),(5,1)$ when $g=7$, apart from two configurations involving a biquadratic field \cite[Thm.~5.3]{Ntransfer}. This extends \cite[Thm.~1.2]{W} conditionally by two dimensions.
\end{itemize}

The table shows what a supplied locus of dimension $d$ in the split Gaussian tenfold domain would give. Here $\cB(M)$ denotes all signatures $(p,q)$ with $p,q\le M$, in all discriminants.

\begin{center}\small
\begin{tabular}{@{}cll@{}}\toprule
$d$&guaranteed&generic or certified conormal\\\midrule
25&$\cB(5)$ except other classes of $(5,5)$; $g\le7$&same\\
24&$\cB(4)+(5,1)$; $g\le7$&same\\
23&$\cB(3)+(5,1)$; $g\le6$&also $(4,3)$; $g\le7$\\
22&nothing global&$\cB(3)+(4,2)+(5,1)$; $g\le7$\\
21&nothing global&$\cB(3)+(5,1)$; $g\le6$\\
$\le20$&nothing global&nothing global\\\bottomrule
\end{tabular}
\end{center}

If \cite{r67} is assumed, the first substantial gain for $\Q(\ii)$ is at $d=24$. For a field in which nonsplit sixfolds are open, and \cite{r75} argues that cover constructions with reflections cannot supply them, the attractive targets are a locus of codimension at most one in the eightfold domain or at most two (four if certified) in the tenfold domain. The tenfold has the advantage that the Euler characteristic imposes no known field-dependent constraint on seeds over fivefolds \cite{r131}, \cite[\S6.3]{lift}.

\subsection{A budget for defects across all ranks}
The boldest use of Theorem~\ref{thm:absorb} abandons the fight for the last direction at fixed $n$. Suppose one construction, uniform in $n$, yields supplied loci $Z_n\subset D(n,n)$ of codimension $c(n)$ for infinitely many $n$.

\begin{theorem}[{\cite[Thm.~6.1]{Ntransfer}}]\label{thm:budget}
\begin{enumerate}[label=(\alph*)]
\item If $\sup_n(n-c(n))=\infty$, then $\det$ is supplied for every signature over $K$, with no assumption on conormals.
\item Assume generic or certified conormals and $c(n)=\alpha n^2$ for every $n$. Completing iteratively with blocks of the sizes already obtained, the process continues through all ranks if $\alpha<1/4$ and a large enough initial range is known, and never starts if $\alpha\ge1/4$. Starting with all of $D(3,3)$ known, it succeeds numerically for $\alpha\le0.18$.
\item Two partial loci can complete each other: an auxiliary locus of dimension $e$ in $D(k,k)$ together with a surface lets a locus in $D(m+k+1,m+k+1)$ of codimension at most $e+1$, with generic conormal, supply all of $D(m,m)$.
\end{enumerate}
\end{theorem}
\begin{proof}
(a) Use $n-m$ surfaces. (b) Blocks of side at most $M$ filling a complement of side $k$ have capacity $\fl{k/M}M^2+(k\bmod M)^2$. To reach $m=M+1$ from $n=2M+1$ one needs $M^2\ge\alpha(2M+1)^2$. Any such filling has capacity at most $M(n-m)<n^2/4$. (c) Apply the proof of Theorem~\ref{thm:crit} with $\mathsf B_\tau$ replaced by the tangent space of the auxiliary locus.
\end{proof}

Under (a) the Hodge conjecture would follow on all products of standard abelian varieties with endomorphism field $K$, in every dimension \cite[Prop.~5.2]{Ntransfer}. The specification this sets is a seed on $E^n$ whose unresolved obstructions stay bounded, or grow more slowly than $n$, as $n\to\infty$. Maximal isotropic subspaces of dimension independent of $n$ do exist for abstract excess modules of exterior type \cite[Prop.~6.2]{lift}. No known construction comes close: loci of dimension proportional to $n$, such as those of Part~I or cyclic Prym loci, reach nothing beyond fourfolds.

\section{Limits of the half cube and of composite seeds}\label{sec:limits}

Two further searches for a way around the known ceilings ended in structural obstructions. We state the main ones; proofs are in \cite{Nescape,Nmoon}.

\subsection{Beyond fifteen of sixteen}
Let $x(F)=\dim\Ext^2(F,F)-12$ be the excess of an object on a fourfold at the generic point of a deformation along the secant directions. Semiregularity means $x=0$; under saturation of the half-rank bound the codimension of the image is $x/2$ \cite{barrier}.

\begin{theorem}[{\cite[Thms.~A, B]{Nescape}}]\label{thm:heart}
Let $\cS$ be any half cube on $E^4$ built from two simple semihomogeneous objects per axis, with $q$ the product of the four Hom dimensions, and work in a curved deformation model as in \cite[\S3]{Q}.
\begin{enumerate}[label=(\alph*)]
\item For an indecomposable twisted object $F$ of multiplicity $m$ in the heart generated by $\cS$, with class on the secant plane, $x(F)\ge8(q-1)m^2+8m+2$. With a translation group $H$ replace $q$ by $q/|H|$. With inversion alone $x(F)\ge2$.
\item For twisted complexes over several levels, the self-extensions of degree two on one level interact only with adjacent levels. If $q\ge4$ and each level has its class on the secant plane, no such object is semiregular, whatever its shifts or negative $\Ext$.
\end{enumerate}
\end{theorem}

\begin{theorem}[{\cite[Thm.~D, Cor.~D2]{Nescape}}]\label{thm:parity}
For every perfect complex on an abelian fourfold linearized under $[-1]$, the equivariant Euler characteristic $\chi_\iota(F)$ is even. Consequently the excess is even in $D(X)^{[-1]}$, and a one-dimensional residual obstruction space of the kind contemplated in \cite[\S14]{T12} cannot occur there. No involution of translation or inversion type exchanges the two isotropic lines of a residual plane for an object with $\Q(\ii)$-secant class.
\end{theorem}
The proof compares, modulo four, the Mukai square of $\ch F$ with the sum of squares of the fixed-point traces, using that the latter define a Boolean function of degree at most four.

The same note shows that no anti-equivalence acts trivially on the secant directions, and that on $X\times X$ a class with one factor in the span of box products is confined to the tensor product of the two secant planes, so that mixed primary solutions in the scalar connected case are gauge transforms of products. What remains open inside this circle of ideas is chiefly an unsaturated lift, justified by some mechanism other than trace identities.

\subsection{Assembling large cycles from small seeds}
Could cycles in unbounded dimension be assembled from objects on small abelian varieties? Call a class in $H^*(A)$ \emph{composite of width $\le4n_0$} if, in some orthogonal decomposition of $H^1(A)\oplus H_1(A)$, it is a pure tensor of spinors each of effective rank at most $4n_0$. This includes the Chern character of any external product of objects on varieties of dimension at most $n_0$, followed by isogenies, twists, duality and Fourier--Mukai or Orlov transforms.

\begin{theorem}[{\cite[Thms.~1, 2, 4, Cor.~3(b)]{Nmoon}}]\label{thm:confine}
Let $w$ be a composite class of width $\le4n_0$ invariant under the Hodge group of $A$.
\begin{enumerate}[label=(\alph*)]
\item Each essential factor of $w$ lives on a Hodge-stable piece isomorphic to $H^1(B_i)$ for an abelian subvariety $B_i\subset A\times A^\vee$ of dimension at most $2n_0$, and carries a Hodge class on $B_i$ controlling its stabilizer in the Lefschetz algebra.
\item No irreducible constituent of $H^1(A)_\C$ of dimension above $2n_0$ is affected. On the part of $A$ built from such constituents, everything derived from any number of composite classes is invariant under the full Lefschetz algebra, also after chains of specialization.
\item Allowing arbitrary changes of spinor model gains at most a factor of two in seed size over using Hodge classes on varieties of dimension $n_0$ directly.
\end{enumerate}
\end{theorem}
The bound in (b) is attained by Markman's construction \cite{M1,M2}. For a simple factor with endomorphism algebra an imaginary quadratic field, seeds must have dimension at least half that of the factor.

For nonstandard Hodge groups more may be needed. On powers of a Mumford fourfold with CM companions, composite seeds of dimension at most seven yield only invariants of $\mathrm{Sp}_8$, while dimension eight suffices at the level of classes \cite[Cor.~6]{Nmoon}. The hypothesis that each composite class is separately invariant is essential; sums of individually noninvariant classes, of which the half cube itself is an example, count with their full size.

Several other mechanisms were examined without success \cite[\S6]{Nmoon}, among them extending the surface construction of \cite{CM} to moving sources and producing bounded-degree cycles on reductions in the sense of \cite{h2852}.

\section{Assessment and next steps}\label{sec:outlook}

\begin{center}\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.3\textwidth}>{\raggedright\arraybackslash}p{.64\textwidth}@{}}\toprule
Ingredient of \cite{Q}&Behaviour under scaling\\\midrule
Seed and Chern character&Uniform in $n$ for $\Q(\ii)$. For other fields, multiplicities grow exponentially or the half-cube shape is lost.\\
Primary equation&Solvable on all cycles and paths; obstructed for scalars on dense graphs such as $K_5-e$. Solvable for every $K$ when $n\le4$.\\
Trace identities&Valid in all $n$; governed by a crossing rule for chords.\\
Moduli and obstructions&$H^1$ and $H^2$ of a cubical complex, plus $2^k-2$ per missing pair.\\
All-orders induction&Closes on $C_5$ with $15$ of $25$ dimensions. Blocked for $n\ge6$ at generic periods.\\
Transport and detection&Uniform in $n$ and in $K$.\\
Global consequences&To reach all $2m$-folds, codimension at most $n-m$; more, up to the size of the auxiliary domains, with a certified conormal.\\\bottomrule
\end{tabular}
\end{center}

The dimension count explains the overall picture. Sparse graphs of bounded degree carry $O(n)$ period directions and, on cycles, exactly $n$ moduli, while the obstruction space and the period domain both grow like $n^2$. Chirality halves the obstruction space at no cost, which is enough precisely when every chord has length two.

We see four concrete continuations.
\begin{enumerate}
\item \emph{Prove Conjecture~\ref{conj:law}.} The two-strand form and the transformation of each flow class by fourth roots of unity suggest a formulation of the transferred $A_\infty$ structure covariant under partial Fourier transforms. Such a formulation might also explain the behaviour of directed periods.
\item \emph{Graphs of higher degree.} On five axes, several graphs with a vertex of degree three have $b_2=0$ and a small diagonal obstruction space, for instance of dimension four for a triangle with a pendant path. They need three channels at one axis, hence line bundles of degree two, and with those the cubic terms on stars studied in \cite[\S2]{Q} return. Whether chirality controls these is open.
\item \emph{Denser support through a different mechanism.} Theorem~\ref{thm:budget} rewards any uniform construction with sublinear defect. Within the half cube this would require support on $\sim n^2/2$ edges, hence many channels per axis or matrix-valued arrows.
\item \emph{A seed for a new field at $n=5$.} The target is codimension at most two. The weighted half cube is too heavy there; irregular supports with more than two slopes per axis were hardly explored.
\end{enumerate}

\paragraph{Reproducibility.} The script \repo{checks/check.py} verifies the identities of Part~I, certifies Proposition~\ref{prop:cert}, and runs the main numerical experiments of \S\S\ref{sec:pentagon} and~\ref{sec:ladder}; \repo{checks/explore.py} reruns the exploratory ones on directed periods. The scripts in \href{\repourl/tree/main/notes}{\texttt{notes/}} accompany Parts~II and~III. Computations check finite instances and do not replace the proofs.

\section{Formalization and provenance}\label{sec:formal}

\subsection{What has been checked in Lean}

The \href{\repourl/tree/main/lean}{accompanying repository} contains a development in Lean~4 over Mathlib covering this paper and the five notes \cite{D,Q,S16,T12,AT}. It reuses modules of the Tau Ceti library \cite{tauceti} for homological perturbation, brackets of matrix units, subdirect products of Lie algebras and the generic rank of polynomial matrices. The development contains no abelian varieties, Dolbeault complexes or algebraic cycles. It checks the combinatorial, algebraic and arithmetic content of the arguments. Every geometric or analytic input is either built into the definitions of a model or stated as an explicit hypothesis, and no axioms beyond the three standard ones of Lean are used. A conditional theorem certifies a deduction and says nothing about its inputs. The parts are mostly independent, so a result proved in one part often enters another as a hypothesis.

{\small
\renewcommand{\arraystretch}{1.2}
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{.2\linewidth}>{\raggedright\arraybackslash}p{.42\linewidth}>{\raggedright\arraybackslash}p{.32\linewidth}@{}}
\toprule
Result & Checked in Lean & Assumed\\
\midrule
\endhead
\S\ref{sec:chiral}, Lem.~\ref{lem:trace} & Equations \eqref{eq:char}--\eqref{eq:compl}; invariance of traces of powers of the curvature; the case $j=1$. & A curved algebra with a closed trace; vanishing of the untwisted trace.\\
Prop.~\ref{prop:branch}, Thm.~\ref{thm:chords}, Cor.~\ref{cor:max} & The full statements. & No inputs.\\
Prop.~\ref{prop:hochster}, Cor.~\ref{cor:b1}, Prop.~\ref{prop:surface} & The decomposition on cochains; disconnected cuts on cycles and paths; cells and $b_2=0$ for $X_{C_5}$. & The cochain model of \S\ref{sec:cube}.\\
Prop.~\ref{prop:feas} & Parts (a) and (c); a certificate excluding $K_5-e$ and $K_5$. & No inputs.\\
Thm.~\ref{thm:decomp}, Lem.~\ref{lem:select} & Kernel, clearing, decomposition and $\dim O_h$; the combinatorics of one tree. & The formulas for $[\delta,-]$; equivariance of the trees.\\
Lem.~\ref{lem:cherry}, \ref{lem:theta} & The chiral form of the quartic term; solutions and derivatives. & The sign table of \cite{Q}; $KK'=F_v/16$.\\
Lem.~\ref{lem:disj}, Thm.~\ref{thm:lock}, Cor.~\ref{cor:lock}, Prop.~\ref{prop:phases}, Cor.~\ref{cor:solve} & Locking on arbitrary graphs; the phases \eqref{eq:phases} and \eqref{eq:penta}; the count of solutions and the derivative. & No inputs beyond \eqref{eq:square}.\\
Prop.~\ref{prop:ten}, Thm.~\ref{thm:pentagon}, Cor.~\ref{cor:dim15} & The ten traces; the induction over all orders; \eqref{eq:lead}; independence of the leading coefficients. & Support, clearing, variation and trace vanishing for the curvature.\\
Prop.~\ref{prop:psi}, \S\ref{ssec:detect} & The formula for $\Psi$ in every dimension; distinct eigenvalues and rational projectors. & Factorization over axes; the eigenspace decomposition.\\
Thm.~\ref{thm:tenfold} & Generation of $\mathfrak{sl}_{10}$; the dimension count; assembly of the conclusion. & The transport of \cite{Q}; properties of the locus; \cite[Thm.~1.8]{Milne}.\\
Prop.~\ref{prop:strands}, \ref{prop:solved}, \ref{prop:directed} & The two-strand identity; the matrix formula; directed periods. & Conj.~\ref{conj:law} for Prop.~\ref{prop:solved} and~\ref{prop:directed}(a).\\
Thm.~\ref{thm:weighted} & Conservation of the flux, local solutions, tensor factorization and signs for (a). & The reduction of $\delta^2=-\ev(\xi)$.\\
Thm.~\ref{thm:mult} & The full statement, including the enumeration behind (b). & No inputs.\\
Prop.~\ref{prop:gentransport} & The chart, the operator identities, the transported character and detection. & An abstract model of the operators.\\
Thm.~\ref{thm:crit}, \ref{thm:absorb} & The forward direction of Thm.~\ref{thm:crit}; all of Thm.~\ref{thm:absorb}. & Supply rules of \cite{W}; transversality and density.\\
Thm.~\ref{thm:budget} & Parts (a) and (b), including the threshold $1/4$. & The completion rule.\\
Thm.~\ref{thm:heart}, \ref{thm:parity}, \ref{thm:confine} & The numerical bounds; the congruence modulo four; invariance of derived tensors. & Dimension counts and fixed-point formulas of \cite{Nescape}; the tensor setting of \cite{Nmoon}.\\
\bottomrule
\end{longtable}}

Proposition~\ref{prop:cert}, which rests on a large enumeration, Theorems~\ref{thm:weighted}(b) and~\ref{thm:budget}(c), the analytic argument for the converse in Theorem~\ref{thm:crit} and the consequences for $g\le7$ in \S\ref{sec:transfer} are not formalized. Theorem~\ref{thm:confine} is covered only in outline.

For the source notes the development treats the primary equation, the path identities and the obstruction to scalar phases in \cite{D}; the transfer identities, the quartic sign table, the linear obstruction quotient, the all-orders induction on the four-cycle, the operator identities of the transport, the Hodge group criterion and the quadric among the means in \cite{Q}; the persistent obstruction in \cite{S16}; the second all-orders induction and the rank bounds in \cite{T12}; and the transfer lemma, the tensor tests and the selection of arcs in \cite{AT}. The finite-jet computations in the first half of \cite{T12} and the coherence argument in \cite[\S11.6]{Q} are left out. A \href{\repourl/blob/main/PROOF_MAP.md}{proof map} links each item to its Lean declarations, and a \href{\repourl/blob/main/INPUTS.md}{list of inputs} records the hypotheses.

Ten self-contained statements are also exposed as independent targets for Lean's Comparator. Among them are the vanishing of odd traces in Theorem~\ref{thm:chords}, Proposition~\ref{prop:feas}(a) and~(c), the generation of $\mathfrak{sl}_{2n}$ along a graph, Theorem~\ref{thm:mult}(c), a case of Theorem~\ref{thm:absorb}(a), the isotropy step of \cite[\S10.3]{Q} and the selection lemma of \cite[p.~12]{AT}.

The formalization led to several corrections of an earlier draft. In \S\ref{sec:fields} support on one parity class now requires that $\alpha$ be real or purely imaginary, the conserved flux is written with $|m|$, and the proof of Theorem~\ref{thm:weighted}(a) in \cite{Nfields} uses integrality at every corner. The power of $\vol$ in \S\ref{ssec:detect} was corrected to four. Lemma~\ref{lem:theta} reverses the sign of $t$ for $\Theta=-1$, Proposition~\ref{prop:directed}(a) is restricted to paths in the direction of $Z$, and Theorem~\ref{thm:budget}(b) assumes loci in every dimension and includes the boundary value $\alpha=1/4$. A few nondegeneracy hypotheses were made explicit.

\subsection{Contributions and use of AI}

Aditya Bhattad supplied the source notes \cite{D}--\cite{barrier}, set the direction of the project and requested its preparation for deposit. Those notes were written in January 2027 by AI research agents in a workspace he directed.

Grok~5, working as an agent in Grok Build, selected the specific questions, found and proved the results of this paper, searched the literature, wrote the text, the supplementary notes and the computational checks, and designed and wrote the Lean formalization. No independent human verification of the proofs or of their correspondence with the Lean statements is claimed.

\end{document}